\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.12in,headheight=15pt]{geometry}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{15,70,95}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Computably enumerable degrees of projective rank and packing on finite graphs},pdfauthor={},pdfsubject={Graph theory and computability}}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\xiK}{\xi_{\mathbb K}}
\newcommand{\pK}{\alpha_{\mathrm p,\mathbb K}}
\newcommand{\KK}{\mathbb K}
\newcommand{\hop}{\mathbf{0}'}

\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\bx}{\mathbf X}
\newcommand{\bxz}{\mathbf X^{0}}
\newcommand{\bxi}{\mathbf X^{[t]}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\indicator}{\mathbf 1}

\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries Computably enumerable degrees of projective\\[3pt]
rank and packing on finite graphs\par}
\end{center}
\begin{abstract}
The Turing degrees of the projective rank and projective packing
number of a finite graph can be prescribed independently. The
possible pairs are exactly the pairs of computably enumerable
degrees. Each pair occurs on a single graph with the same values
over the rationals, reals and complex numbers. Both the graph and
its complement can have diameter two even after a prescribed
number of vertex deletions. In particular a fixed graph can encode
the halting problem in each of its two values.

We give a finite system of matrix equations for storing infinitely
many choices of representations and reading a geometrically
discounted sequence of their ranks. A uniform linear estimate in
rank distance permits replacement of the equations by an unweighted
graph. A gap for tailored nonlocal games then gives a binary
choice at each reading time. We obtain algebraically independent
Liouville values in prescribed degrees, a $\Sigma^0_3$-complete
computability problem, and fixed graphs for which the least
dimension at precision $2^{-m}$ eventually exceeds every computable
function of $m$.
\end{abstract}

\section{The two graph parameters}\label{sec:intro}

For a nonempty finite simple graph $G$ choose an orthogonal projection
$P_v$ on $\KK^D$ for each vertex, where $\KK=\Q,\R$ or $\C$ and
$D\ge1$. The form is the usual positive definite one. Require
\[
                         P_uP_v=0\quad(uv\in E(G)).
\]
The \emph{projective rank} and the \emph{projective packing number} are
\begin{equation}\label{eq:definitions}
 \xiK(G)=\inf\left\{\frac Dr:\ \rk P_v=r>0\ \text{for every }v\right\},
 \qquad
 \pK(G)=\sup\frac1D\sum_v\rk P_v .
\end{equation}
The supremum allows rank zero. The usual complex projective rank is
$\xi_f(G)=\xi_{\C}(G)$. Realifying a complex projection doubles dimension
and rank and preserves the zero products. Thus real and complex values
agree in both definitions. We make no assumption about equality with
the rational values.

A real number is given to an algorithm by a procedure returning a rational
within $2^{-m}$ on input $m$. An oracle for a family receives the family
index as well. Reductions below work for any such approximations, without
information in a choice of rounding. We use $\hop$ for the Turing degree
of the halting problem.

A set is \emph{computably enumerable} (c.e.) if a program lists its
members, allowing repetitions. A c.e.\ degree is a Turing degree
containing a c.e.\ set. We write $\mathbf{0}$ for the computable degree.
For $k\ge0$ say a graph has property $\mathcal D_k$ if, deleting
any set of at most $k$ vertices, both the remaining graph and its
complement are connected with diameter exactly two.

\begin{theorem}[Degree classification]\label{thm:classification}
For any fixed field $\KK$ among $\Q,\R,\C$, the pairs
\[
                     (\deg_T\xiK(G),\deg_T\pK(G))
\]
as $G$ varies over nonempty finite simple graphs are exactly the
ordered pairs of c.e.\ degrees. Given indices enumerating two sets
of the desired degrees and $k\ge0$, one can effectively produce a
graph with property $\mathcal D_k$ realizing this pair. On these
examples each value is the same over all three fields.
\end{theorem}

The two coordinates can therefore have very different computational
behavior. One may hold the packing number at an integer while the
projective rank computes halting, or interchange their roles. The
field assertion concerns the constructed examples. It does not
identify rational and real values for a general graph.

We record the following special case separately because it can also
be obtained by a shorter argument which preserves a whole family of
values at arbitrary precision.

\begin{theorem}\label{thm:main}
There is a finite connected simple graph $W$ of diameter two such that
\[
             \deg_T\xiK(W)=\deg_T\pK(W)=\hop
                 \qquad(\KK=\Q,\R,\C).
\]
In particular all six values are transcendental, and none of the extrema
is attained in finite dimension.
\end{theorem}

The difference between a family and a single value matters here. A
procedure assigning the number $0$ or $1$ according to whether an input
machine halts can encode an undecidable problem even though every one of
its outputs is a computable real. Our first step produces a family of
graphs with a promise gap. The next theorem gives the passage to a single
value. Its construction is independent of the game reduction.

\begin{theorem}[Encoding a sequence]\label{thm:sequence}
Let $G_1,G_2,\ldots$ be a computable sequence of nonempty finite simple
graphs. There are a finite graph $B$ of order $n$, a finite graph $U$,
integers $L$ and $c\ge3$, and a strictly increasing computable sequence of
nonnegative integers $t_i$ such that, with $\lambda_i=(1-1/c)c^{-t_i}$,
\begin{align}
 \pK(B)&=L+1-\sum_{i\ge1}\lambda_i
                        \left(1-\frac1{\xiK(G_i)}\right),\label{eq:packing}\\
 \xiK(U)&=2n-\pK(B).\label{eq:rank}
\end{align}
The data are common to all three fields. Each left side has the Turing
degree of the family $(\xiK(G_i))_{i\ge1}$ for that field.
\end{theorem}

The constants need only be fixed for each sequence. We do not use a bound
on the size of a smallest such graph. In particular this is an existence
result, with no claim that the resulting adjacency matrix would be
practical to list.

\subsection{Further conclusions}\label{sec:overview}

Several refinements go beyond the classification of pairs. We state
them together to clarify which kinds of information about a real
number the graph construction preserves. A Liouville number here
means an irrational real $x$ such that for every positive integer $d$
there is a rational $p/q$ with $q>1$ and
$0<|x-p/q|<q^{-d}$. A finite tuple is algebraically independent if
no nonzero polynomial with rational coefficients vanishes on it.

\begin{theorem}[Simultaneous arithmetic]\label{thm:arithmetic}
Prescribe a finite list of pairs of c.e.\ degrees and $k\ge0$.
There are graphs with property $\mathcal D_k$, one for each pair,
realizing the list simultaneously over the three fields. The tuple
formed by taking one rank and one packing number per graph is
algebraically independent, and all its entries are Liouville numbers.
\end{theorem}

Thus two transcendental values on one graph may both have computable
approximations, or have incomparable degrees when the two prescribed
c.e.\ degrees are incomparable. One may even prescribe repeated degrees
while retaining algebraic independence. We allow finitely many
graphs in this assertion. We do not need a choice of one infinite
family for which every finite subfamily works.

\begin{theorem}[Recognizing computable values]\label{thm:index}
For each of the three fields and for either parameter, the set of
finite graphs on which the value is computable is
$\Sigma^0_3$-complete under computable many-one reductions.
This also holds for the property that both values are computable.
Hardness persists on $\mathcal D_k$ for each fixed $k$, on examples
where the values agree across the fields.
\end{theorem}

Here a $\Sigma^0_3$ predicate has the form
$\exists i\,\forall j\,\exists t\,R(e,i,j,t)$ with $R$ computable.
The input $e$ in the graph problem is a finite adjacency matrix.
The quantifiers express the existence of an algorithm approximating
a fixed value to every precision. This differs from deciding a
single strict inequality for the same input.

\begin{theorem}[Dimension growth]\label{thm:fast}
There is a fixed graph with property $\mathcal D_k$ for which both
parameters have degree $\hop$ over the three fields, and for which
the following holds for either parameter. Over $\R$ and $\C$, the
least ambient dimension permitting error at most $2^{-m}$ eventually
exceeds every total computable function of $m$. Over $\Q$ the
same conclusion holds for the least joint bound on dimension and
entry heights.
\end{theorem}

A general noncomputability argument only excludes a computable
bound valid at all sufficiently large $m$. Theorem~\ref{thm:fast}
also excludes a computable bound valid at infinitely many $m$.
We give an example with the same degree for which such an
infinitely-often bound exists. The distinction is related to
regaining approximability as studied by Hertling, H\"olzl and
Janicki \cite{HHJ}.

\subsection{Why the encoding has two versions}

We first give a formula for arbitrary projective ranks. At stage
$i$ a matrix report tests one representation of $G_i$. The
least attainable relative loss is $1-1/\xiK(G_i)$ in the limit.
Each relation contributes its own rank penalty at an earlier time,
where its coefficient in the discounted sum is larger. The stored
objects for different graphs may operate on unrelated spaces of
unbounded dimension. They must be accessed by the same four
matrices and with the same choice of coordinate system at every
stage. This is the purpose of the address construction in
Section~\ref{sec:storage}.

There is a subtle reason that this first formula is insufficient
for degree classification. A game reduction may promise either a
perfect strategy or a value separated from one by a constant. The
second branch can still carry additional information in its exact
optimum. A graph encoding these optima will recover every yes or no
answer but can have a higher degree than the answer set.
In Section~\ref{sec:binary} we let a projection select a subspace on
which all questions must have complete answers. At a negative
instance the linear estimate forces the rank of this projection
to be paid for entirely by earlier penalties. At a positive
instance the entire space is available. The two resulting optimal
contributions are exactly zero and one.

A second issue is the background contributed by idle times. For
degree coding a computable offset is harmless. For rationality and
algebraic independence an uncontrolled computable offset could
invalidate the conclusion. A separate event measures the weights
of the reading times in the same finite system. Adding its rank
removes that background, leaving an integer plus a sum of positive
rational weights indexed by the c.e.\ set. This also permits one
clock to control several coordinates without imposing an arithmetic
relation between them.

\subsection{Context and dependence on earlier work}

Man\v{c}inska and Roberson introduced projective rank in the study of
quantum graph homomorphisms \cite{MR}. Hogben, Palmowski, Roberson and
Severini identified it with fractional minimum positive semidefinite
rank on the complement \cite{HPRS}. The complementary parameter also
occurs in the asymptotic spectra of graphs \cite{Zuiddam,LiZ}. Thus the
theorem supplies a specific spectral point which takes a noncomputable
value on a finite graph. It gives no conclusion about the computability of
Shannon capacity. One must also distinguish positive semidefinite fits
from unrestricted block fits in the fractional Haemers bound
\cite{BukhCox}. Section~\ref{sec:inertia} quantifies one aspect of this
distinction.

The game graph used below is adapted from Man\v{c}inska, Roberson and
Varvitsiotis \cite[Lemma~4.3 and Theorem~4.4]{MRV}. We need quantitative
control of the supremum even when no optimum exists. Synchronous
correlations and tracial models have a substantial literature
\cite{PSS,DP}. Harris gives reductions for perfect and approximate
quantum colorings \cite{Harris,Harris2}. Gribling, de Laat and Laurent
study dimension and graph parameters by noncommutative polynomial
optimization \cite{GLL}. Here finite dimension is required throughout,
with no uniform bound. We use exact orthogonality on every edge even
in sequences approaching a supremum.

The game input is the tailored-game theorem of Bowen, Chapman and Vidick
\cite[Theorem~2.31]{BCV}, in the line of work on
$\mathrm{MIP}^{*}=\mathrm{RE}$ \cite{MIP}. Their permutation completeness
is useful for the rational case. Undecidability of a uniform approximation
problem also occurs in the universal theory of the hyperfinite factor
\cite{GH,Goldbring}. A different fixed-object construction, for the
parallel repetition exponent of a classical game, is proposed in
\cite{Goel}. Our argument is independent of that exponent.

Slofstra's group embeddings and nonclosure theorem
\cite{SloEmbed,Slo} separate perfect realization from approximation.
The two doubling steps in Section~\ref{sec:encode} follow
\cite[Section~4]{Slo}. Our error estimates count dimensions of images
of residual matrices. Small operator norm alone gives no such control.
For a different quantitative relation between approximation and
dimension see Slofstra and Vidick \cite{SV}.

We adapt the graph conversion, zero test and geometric recurrence of
the preprint \cite[Sections~4--14]{GanzField}. The field and
transcendence constructions in \cite{GanzField,GanzAlgebra,GanzTrans}
concern arithmetic variation of rank values. Here the field stays fixed.
The new issue is to optimize unrelated, possibly noncommuting graph
representations at infinitely many stages using a single finite list of
relations. We give the full argument, including the portions adapted
from those preprints. None of their main theorems is required.

A computability distinction also arises in information theory.
The graph input description and the description of a channel by
computable real transition probabilities present different
effectivity questions \cite{BDgraph,BDchannel}. Orthogonality
methods for entanglement-assisted coding are developed in
\cite{Cubitt}. Our instances are explicit finite combinatorial
objects. Precision is the only variable in the oracle problem for
one such object. A complementary perspective on the computational
hierarchy of nonlocal games appears in \cite{MNY}. Here the upper
bound in the hierarchy comes from searching for effective convergence
of a one-sided sequence.

There is a useful analogy with results realizing prescribed
semicomputable quantities in finite descriptions. Hochman and
Meyerovitch \cite{HM} characterize the values of the entropies of
multidimensional shifts of finite type. Theorem~\ref{thm:classification}
is a classification of degrees. We do not assert that every real
with an appropriate one-sided approximation and numerical range
occurs as a graph value. For the arithmetic conclusions one can
compare general constructions by category methods such as
\cite{KTW}. Here the coordinates must arise from a single effective
schedule and retain prescribed computability properties, so we use
a direct estimate on rational partial sums.

\subsection{Organization}
Section~\ref{sec:gap} proves the uniform gap and the graph identity
\eqref{eq:rank}. Section~\ref{sec:encode} states the estimate on a
finite matrix system that suffices for \eqref{eq:packing}.
Sections~\ref{sec:storage}--\ref{sec:levels} construct that system.
Section~\ref{sec:degree} proves the sequence theorem and the first
fixed-graph result. Sections~\ref{sec:dimension} and~\ref{sec:inertia}
give consequences requiring only these results.

The second part begins in Section~\ref{sec:binary} with the
binary encoding. Sections~\ref{sec:calibrate} and~\ref{sec:effect}
establish its exact formula and effectivity. The graph construction
for pairs of degrees is in Section~\ref{sec:pair}. Sections
\ref{sec:arith}--\ref{sec:rate} prove the remaining theorems.
Sections~\ref{sec:comparison} and~\ref{sec:relations} analyze
equality and polynomial relations on a shared clock.
Sections~\ref{sec:stability} and~\ref{sec:examples} give an
unconstrained penalty formulation and finite checks.

\setcounter{tocdepth}{1}
\tableofcontents
\section{From games to uniform approximation}\label{sec:gap}

We use two elementary facts about the coefficient field. If $V$ is a
rational subspace, the projection onto it is rational. For a basis
matrix $A$ it is $A(A^{\mathsf T}A)^{-1}A^{\mathsf T}$, with the zero
case understood. A rational orthonormal basis may require amplification.

\begin{lemma}\label{lem:four}
The orthogonal sum of four copies of any positive definite rational
space of dimension $d$ is rationally isometric to $\Q^{4d}$ with the
standard form. Consequently the two ratios in \eqref{eq:definitions}
are unchanged if arbitrary positive definite rational ambient forms
are allowed.
\end{lemma}
\begin{proof}
Diagonalize by orthogonalization without taking square roots. A positive
rational $a=b/c$ is a sum of four rational squares by applying Lagrange's
four-square theorem \cite{HW} to $bc$ and dividing the coordinates by
$c$. Left multiplication by the quaternion of those four coordinates
has rational matrix $M$ with $M^{\mathsf T}M=aI_4$, by multiplicativity
of the norm. Apply this to each diagonal entry. Repeating every
projection four times multiplies all ranks and the dimension by four.
\end{proof}

\begin{lemma}[Equal ranks]\label{lem:layers}
Given a graph $H$ on $n\ge1$ vertices, one can construct a graph $A(H)$
with
\[
                     \xiK(A(H))=2n-\pK(H).
\]
\end{lemma}
\begin{proof}
Label the vertices of $H$ and the layers by $\Z/n\Z$. Use $n$ anchor
vertices forming a clique, and $n$ further copies of $H$ called layers.
Vertex $(i,\ell)$ in layer $\ell$ is adjacent to every anchor except
$\ell$. Between different layers join vertices exactly when their
first indices differ.

Given a packing on $\KK^d$ of ranks $r_i$, take one copy of $\KK^d$
per anchor and an additional summand of dimension $d-r_i$ per index
$i$. The anchor uses its entire copy. Vertex $(i,\ell)$ uses its old
subspace inside copy $\ell$ plus the additional summand for $i$.
All ranks are $d$. The dimension is $2nd-\sum_i r_i$.

Conversely let the common rank be $r$ and write the ambient space as
the sum of the $n$ orthogonal anchor spaces and a remainder of dimension
$f$. Project the space at $(i,\ell)$ onto that remainder, obtaining
$V_{i,\ell}$. Whenever both indices differ the projected spaces are
orthogonal, since the only other components belong to different
anchors. For each fixed $i-\ell$ the dimensions of the projected
spaces therefore sum to at most $f$. Summing over the $n$ differences,
some layer has $\sum_i\dim V_{i,\ell}\le f$. Intersect its spaces with
the anchor for that layer. Their dimensions sum to at least $nr-f$,
and they give a packing of $H$ in dimension $r$, using
Lemma~\ref{lem:four} when necessary. Hence
$\pK(H)\ge n-f/r$. Rearranging gives the lower bound on $(nr+f)/r$.
\end{proof}

\begin{proposition}\label{prop:gap}
From a Turing machine one can compute a graph $H$ and an integer $v$
such that simultaneously for all three fields
\[
 \begin{array}{ll}
    \pK(H)=v &\text{if the machine halts},\\
    \pK(H)\le v-\tfrac12 &\text{otherwise}.
 \end{array}
\]
\end{proposition}
\begin{proof}
Use \cite[Definitions~2.15, 2.16, 2.18, 2.27 and Theorem~2.31]{BCV}.
The output game has finitely many questions and a finite answer set
at each. A synchronous quantum strategy in dimension $D$ gives
orthogonal projections $P^x_a$ summing to $I$ at each question $x$.
The probability for answers $a,b$ on questions $x,y$ is
\[
                 D^{-1}\tr(P^x_a P^y_b)
               = D^{-1}\|P^x_aP^y_b\|_{\mathrm{HS}}^2 .
\]
At a loop the two answers coincide almost surely. If the machine halts,
there is a perfect signed permutation strategy. Its commuting binary
observables at each question give rational projections by taking
products of $(I\pm S)/2$. Otherwise the supremum of winning
probabilities is less than $1/2$. Completeness uses a strategy
commuting along edges. Soundness applies to all the indicated
strategies, with no edge commutation constraint.

Add an untested question with one answer, and let $v$ count all
questions including this one. The finite support of tests is effective,
for example by enumerating the random bits of the bounded-time sampler
in the reduction. For a positive-probability loop at $x$, discard every
answer rejected on that loop. Use a vertex for each surviving question
and answer pair. Make each question a clique and join two vertices
at distinct questions if some positive-probability test rejects that
answer pair in the tested order. The extra question makes $H$ nonempty.
A question with no surviving answers still contributes to $v$.

Every packing has value at most $v$. In the perfect strategy discarded
projections are zero and the displayed trace identity gives zero
products on all edges. Thus the upper bound is attained over $\Q$
and hence over the other fields.

For the converse let a packing have value $v-\delta$. At each
question let $R_x$ be the identity minus the sum of its projections,
with missing answers first given projection zero. Write
$\delta_x=\rk R_x/D$, so $\sum_x\delta_x=\delta$. Add $R_x$ to
one answer from the original answer set. This completes a measurement.
On each test with distinct questions the original parts have zero
rejection probability. Expanding the trace into nonnegative terms,
the total probability involving either added part is at most
$\delta_x+\delta_y\le\delta$, by the two marginals. At a loop the
loss is at most $\delta_x$, including the case of an empty surviving
set. The completed strategy therefore wins with probability at least
$1-\delta$. In the nonhalting case $\delta\ge1/2$, as required.
\end{proof}

Every $\pK(G)$ is uniformly lower semicomputable and every $\xiK(G)$
uniformly upper semicomputable. Over $\Q$ enumerate projection matrices
and test the identities exactly. Over $\R$ decide feasibility at each
fixed dimension and rank list by quantifier elimination for real closed
fields \cite{Tarski}. Complex values follow by realification. An oracle
for halting decides whether a monotone rational approximation ever
crosses a given rational strictly. Bisection therefore approximates the
limit, using the bounds $1\le\xiK(G),\pK(G)\le |V(G)|$. The proposition
and Lemma~\ref{lem:layers} give the reverse reductions with error
$1/8$. Both uniform functions have degree $\hop$.

\section{Converting a rank estimate to a graph}\label{sec:encode}

We work over $\Q$ and $\R$ in this section and through
Section~\ref{sec:levels}. All adjoints are transposes in standard
coordinates. A \emph{sign} is a symmetric involution. The corresponding
\emph{event} is the projection $(I+S)/2$. In a noncommutative polynomial
in signs the involution $*$ reverses words. On evaluation it is the
adjoint. Write $d(M)=\rk M$ and measure the error in $M=N$ by
$d(M-N)$. In particular
\begin{equation}\label{eq:rankmetric}
 d(AB-A'B')\le d(A-A')+d(B-B'),\qquad
 |d(A)-d(A')|\le d(A-A').
\end{equation}
The first inequality holds by inserting $A'B$. It makes every fixed
polynomial Lipschitz in rank distance independently of the matrix
dimension. It does not require a bound on the size of any entries.

\begin{proposition}[A finite penalty]\label{prop:compiler}
Consider finitely many polynomial equations in signs over $\Z[1/2]$
with a distinguished event $E$. In dimension $D$ let $\eta$ be the
largest rank of an equation residual. Suppose that for each field
there is $x_{\KK}\in[0,1]$ such that
\begin{enumerate}
\item every assignment of signs satisfies
$d(E)\le x_{\KK}D+C\eta$ for some fixed constant $C$,
\item there are assignments in dimensions tending to infinity with
$\eta/D\to0$ and $d(E)/D\to x_{\KK}$.
\end{enumerate}
There are a graph $B$ and integer $L$, common to the two fields, with
$\pK(B)=L+x_{\KK}$.
\end{proposition}

We prove the proposition in four steps. First we simulate the equations
by partitions of unity with prescribed orthogonalities. We then discard
the requirement that each partition sum to the identity and charge
a fixed integer for every lost dimension. The linear error bound in
part~1 is essential for this last operation.

\subsection{Partitions and signed words}\label{sec:partition}

A partition is a finite list of pairwise orthogonal projections with
sum $I$. Its parts may vanish. We may also specify conflicts $PQ=QP=0$
between parts of different partitions. Use a binary partition for each
sign, represented as the difference of its parts. To require that a
list of signs commute and that only specified joint sign assignments
occur, add a partition indexed by the allowed assignments, conflicting
each part with all inconsistent binary parts. If the added parts are
$R_\sigma$, multiplication of their sum by a binary part shows that
the latter is exactly the sum of the $R_\sigma$ compatible with it.
Conversely the joint products of commuting binary parts form the
required partition if forbidden assignments have zero product.
Thus we may impose commuting products, constants and changes of sign,
and we may designate a union of joint parts by a binary partition.
Forbidden assignments can always be included as parts required to be
zero by conflict with a singleton partition. Use distinct vertices
for distinct occurrences when needed, enforcing equality by agreement
of the corresponding binary partitions. This avoids loops.

Temporarily allow also conjugacies $iji=k$ between signs. We explain
how to require a polynomial to vanish. Clear powers of two and write
it as an integral sum of words with coefficients $+1$ or $-1$,
allowing repetition. Double the sum and pad by cancelling pairs to
a power of two $p=2^a$ with $a\ge1$, common to all equations. Within
each sum pad the words by identity letters to a common positive
length, absorbing each sign of a coefficient into one letter.
Call the resulting words $w_s$ for $s\in\{0,1\}^a$.

Introduce $a$ pairs of signs $(Z_j,F_j)$ with
$F_jZ_jF_j=-Z_j$. Different pairs commute with one another and all
pairs commute with the original variables. Let $D_s$ be the joint
$Z$-parts, indexed by $s$ using eigenvalues $(-1)^{s_j}$.
Let $Q$ be the joint all-positive $F$-part. For
$F^u=\prod_j F_j^{u_j}$, conjugation by $F^u$ carries $D_s$ to
$D_{s+u}$ and $F^uQ=QF^u=Q$. Thus
\begin{equation}\label{eq:sectors}
                      QD_sQ=Q/p,\qquad D_sQD_s=D_s/p .
\end{equation}
The first identity follows by summing the equal compressions.
For the second, in $Q=p^{-1}\sum_u F^u$ only the identity survives
compression by $D_s$.

For each letter position introduce a sign $H$ commuting with all the
$Z_j$. In sector $s$ let the specified signed letter be $A_s$.
Require the joint part of $D_s$ and each outcome of $H$ to conflict
with the opposite outcome of $A_s$. This gives $D_sH=D_sA_s$ by
multiplying out the two binary sums. The product of the successive
$H$'s is therefore $W_0=\sum_sD_s w_s$. By successive conjugacies
form the sign $W_0(2Q-I)W_0^{-1}$. Conflict its positive part with
$Q$. This implies $QW_0Q=0$. Since $Q$ and the $D_s$ commute with
the original signs, \eqref{eq:sectors} gives
\[
                  0=QW_0Q=\frac1p\left(\sum_s w_s\right)Q.
\]
Compressing once more by each $D_t$ and summing yields
$\sum_s w_s=0$. This recovers the original equation.

Conversely on $p$ copies of any solution take the sector signs
diagonal in the copy index and the flips to be the corresponding
permutations. Take $H$ block diagonal with entries $A_s$. Every
introduced sign is symmetric. The zero word sum gives $QW_0Q=0$
and its adjoint, as required for both orders of the conflict.
The construction uses the same copies for all equations. It preserves
the distinguished rank fraction.

\subsection{Removing conjugacies}

We detail the two matrix constructions from the method of
\cite[Proposition~4.2 and its proof]{Slo}. Write $D(u,v)$ for the
block diagonal with entries $u,v$ and $J(u,v)$ for the matrix with
off-diagonal blocks $u,v$, in that order. All extra letters in this
subsection are signs.

For every old sign $x$ introduce $y_x,z_x,w_x$ and use a common $f$.
Require
\[
     x=y_x z_x=f w_x,\qquad
     [y_x,z_{x'}]=0\ \text{for all }x,x',\qquad
     f y_x f=z_x ,
\]
where $[A,B]=AB-BA$ and each prescribed product is commuting.
Replace the old conjugacy $aba=c$ by $w_a y_b w_a=z_c$.
Conjugating this last equality by $f$ gives $w_a z_b w_a=y_c$.
Multiplication yields $w_a b w_a=c$. Conjugation by $f$ fixes
$b,c,w_a$, so $aba=c$. Conversely duplicate the old signs on the
diagonal and take
\[
       y_x=D(x,I),\quad z_x=D(I,x),\quad
       f=J(I,I),\quad w_x=J(x,x).
\]
These choices satisfy all the new relations. Every remaining
conjugacy $iji=k$ now has $[j,k]=0$ among the constraints.

To eliminate such a conjugacy impose six commuting triples, each
with product $I$,
\begin{equation}\label{eq:triples}
 \begin{array}{lll}
     (i,u_1,u_2),&(j,u_2,u_3),&(u_3,u_4,u_5),\\
     (i,u_5,u_6),&(k,u_6,u_7),&(u_1,u_4,u_7).
 \end{array}
\end{equation}
Indeed
$iji=u_1u_2u_2u_3u_5u_6=u_1u_4u_6=u_7u_6=k$.
For the reverse construction again duplicate all old signs, and
use the following seven signs in order.
\[
 \begin{array}{lll}
 J(i,i),&J(I,I),&J(j,j),\\
 J(ji,ij),&D(jij,i),&D(jk,I),\\
 D(j,k).&&
 \end{array}
\]
The two off-diagonal blocks of the fourth matrix are transposes
and $jk=kj$ makes the sixth symmetric. All seven square to $I$.
The products of the first two terms of the six triples, in order,
are $J(I,I),J(j,j),D(jij,i),D(ijij,I),D(kjk,k),D(j,iji)$.
These are exactly the required third terms. Being involutions,
the products force the two factors to commute. Different conjugacies
use distinct auxiliaries on the same doubled space. We have reduced
the entire system to partitions and conflicts.

\subsection{Partial partitions and rank error}\label{sec:penalty}

Let the resulting finite list have $b$ partitions. Take a graph on
the parts, with edges for specified conflicts and between distinct
parts within each partition. For a packing of this graph in dimension
$D$ put
\[
                \Delta=\sum_{\mathcal P}
               \left(D-\sum_{P\in\mathcal P}d(P)\right).
\]
The missing sum $I-\sum_{P\in\mathcal P}P$ is a projection of rank
at most $\Delta$. Take twice the positive part minus $I$ as each
binary sign. This is an actual symmetric involution, and its
negative part differs from the specified negative part by rank at
most $\Delta$.

We claim that every original equation has error at most $C_0\Delta$
for a fixed constant $C_0$. To make the use of approximate relations
precise, take the free unital associative algebra on the parts over
$\Z[1/2]$ and quotient by the two-sided ideal of partition and conflict
relations, including idempotence. The deductions from partitions to
commuting assignments, from \eqref{eq:triples} to conjugacies, and
from \eqref{eq:sectors} to the polynomial equations are identities
in that quotient. They use addition, multiplication, and division
by powers of two only. Inverses of sign words mean reversed words.
In particular none of the deductions uses a conclusion from zero
trace or positivity. Each recovered residual is therefore a finite
sum of left and right multiples of defining residuals. Evaluating
on a packing, each term has rank at most $\Delta$, since all relations
except partition sums hold exactly. The maximum of the finite term
counts suffices for $C_0$. With $E$ read as the positive binary part,
the hypothesis now gives
\begin{equation}\label{eq:penalty}
                       d(E)\le x_{\KK}D+CC_0\Delta.
\end{equation}

\subsection{Lifting and trimming}\label{sec:lift}

In the other direction we need packings with exact zero products.
Start from the approximating assignments in part~2 of the proposition.
In the algebra of matrix sequences modulo the ideal of sequences of
rank $o(D)$ all the given equations hold. The ideal is two-sided by
\eqref{eq:rankmetric} and invariant under transposition. The explicit
extension constructions above apply in this quotient, with block
enlargements by fixed factors. In particular, the product associated
with a joint outcome is a self-adjoint idempotent there. The common
amplification of the original readout leaves its rank fraction unchanged.
Write $D'$ for the enlarged dimension.

For each resulting part choose a representative $A$ and replace
it by $(A+A^{\mathsf T})/2$, changing it by rank $o(D')$. For this
symmetric representative the subspace $\ker(A^2-A)$ is invariant,
as is its orthogonal complement. Keep $A$ on the kernel and set it
to zero on the complement, at another cost $o(D')$. We now have
orthogonal projections with $d(P_vP_w)=o(D')$ on each edge. Replace
$\im P_v$ by
\[
             \im P_v\ \cap\!
                    \bigcap_{w\sim v}\ker P_w.
\]
The lost dimension is at most $\sum_{w\sim v}d(P_wP_v)=o(D')$.
The simultaneous replacements are orthogonal on every edge, because
each retained subspace is orthogonal even to the old neighboring
spaces. All these operations take place over the stated field.
The resulting packing has $\Delta=o(D')$ and $d(E)/D'\to x_{\KK}$.

Choose an integer $K>CC_0$ using the larger constant for the two
fields. Give each vertex weight $K$ times its partition multiplicity
and the readout one extra unit. Every vertex belongs to at least one
partition. The weighted total rank is
\[
                      K(bD-\Delta)+d(E).
\]
By \eqref{eq:penalty} and the preceding construction the supremum of
its ratio to $D$ is $Kb+x_{\KK}$. Replace each vertex by as many
independent copies as its weight, using complete bipartite adjacency
between the copies of adjacent vertices. Duplicating projections
preserves the weighted total. Conversely choosing a maximum-rank
copy at each vertex gives a feasible packing whose weighted total
dominates the unweighted total. This proves
Proposition~\ref{prop:compiler} with $L=Kb$.

\section{Testing many graphs in one space}\label{sec:storage}

Fix the sequence of Theorem~\ref{thm:sequence}. For each field put
$z_i=1/\xiK(G_i)$. This is the supremum of the common rank divided
by dimension over equal-rank representations. We construct a
computable sequence of reports $M_t$ indexed by time $t\ge0$.
Each report is a polynomial evaluated on four fixed signs in a
common space. For every assignment a discounted sum of their ranks
will be bounded below by a sum involving the $1-z_i$. The reverse
bound will hold in the limit over assignments. In particular the
assignments used for short reports cannot be chosen afresh when
we estimate a longer report.

\subsection{A single graph test}

Let $G$ have $q$ vertices. In a positive definite space of dimension
$h$ take orthogonal operators $J$ and $g_a$ for $a\in V(G)$, and
set $J_a=g_aJg_a^{-1}$. The tests are
\begin{equation}\label{eq:tests}
                 I-J^2,\quad
                 (I+J_a)(I+J_b)\quad(ab\in E(G)).
\end{equation}
Use both orientations of every edge. The reward report is $I-J$.
A smaller rank of that report gives a larger final value of the
distinguished event.

\begin{lemma}\label{lem:test}
If $\delta$ is the largest rank of the tests in \eqref{eq:tests}, then
\[
                h-d(I-J)\ \le\ \frac h{\xiK(G)}+3q\delta.
\]
With all test ranks zero, the ratio $(h-d(I-J))/h$ can approach
$1/\xiK(G)$ arbitrarily closely. In these models $J$ may be chosen
a sign and every $g_a$ a product of two signs.
\end{lemma}
\begin{proof}
Keep $J$ on $\ker(I-J^2)$ and extend it by the identity on the
orthogonal complement. The restriction is orthogonal and involutive,
so this gives a sign $\widehat J$ at rank distance at most $\delta$.
Put $P=(I+\widehat J)/2$. Its rank is at least
$h-d(I-J)-\delta$. The conjugate projections $P_a$ have
$d(P_aP_b)\le3\delta$ on edges by \eqref{eq:rankmetric}.
Intersect each image with the kernels of its neighbors and trim to
a common dimension. These operations leave a common dimension at
least $h-d(I-J)-\delta-3(q-1)\delta$. If it is positive it cannot
exceed $h/\xiK(G)$, by Lemma~\ref{lem:four} in the rational case.
This proves the inequality, also when the lower estimate is nonpositive.

For the converse take an equal-rank representation approaching the
supremum. Over $\Q$ take four copies so that each chosen space and
its orthogonal complement have rational orthonormal bases. Each
projection is then orthogonally conjugate to one fixed coordinate
projection $P$. Take $J=2P-I$.

For clarity, an orthogonal operator $g$ over either field factors
into two signs. Split the space into orthogonal cyclic spaces by
taking the span of $\{g^jv:j\in\Z\}$ for a nonzero $v$ and continuing
on its invariant orthogonal complement. On each span the rule
$g^jv\mapsto g^{-j}v$ preserves the Gram matrix, since
$\langle v,g^av\rangle=\langle v,g^{-a}v\rangle$ over either field.
It is well defined by positive definiteness, even in the presence of
relations between orbit vectors. The direct sum $R$ is an orthogonal
involution satisfying $RgR=g^{-1}$. Thus $g=R(Rg)$ is the required
product.
\end{proof}

\subsection{Four signs with arbitrarily many addresses}

Let $S$ be the product of the first two signs and call the other
two $D_*$ and $X$. Define the words
\begin{equation}\label{eq:address}
                         w_j=(S^j D_* S^{-j} X)^2,\qquad j\ge0 .
\end{equation}
On general assignments each word is orthogonal but may fail to be
a sign. This explains the square test in \eqref{eq:tests}.

\begin{lemma}\label{lem:store}
For any signs $s_0,\ldots,s_{b-1}$ on one space $V$ the first $b$
words in \eqref{eq:address} can realize all the $s_j$ simultaneously,
up to common amplification. The identification with repeated copies
of $V$ is the same for every word.
\end{lemma}
\begin{proof}
Use $\bigotimes_{j=0}^{b-1}(V\oplus V)$ and let $S$ cyclically shift
the contents of site $j$ to site $j-1$ modulo $b$. It is a permutation
in product coordinates and factors into two involutive permutations
by reflection of cycles. Let $X$ swap the summands at site zero
and act trivially elsewhere. Take
$D_*=\bigotimes_{j=0}^{b-1}\diag(s_j,I)$.
In the square in \eqref{eq:address} all factors away from zero
cancel. At site zero the product is
$\diag(s_j,I)J(I,I)\diag(s_j,I)J(I,I)=\diag(s_j,s_j)$.
Thus all $s_j$ act on the same factor. No commutation between
the prescribed signs is required.
\end{proof}

Allocate successive fresh addresses to each graph, one for $J$ and
two per vertex for the two factors of $g_a$. In any finite initial
segment choose representations independently, take direct sums of
identical copies to obtain a common dimension and apply
Lemma~\ref{lem:store}. All tests vanish and the reward ranks have
the prescribed approximations. The amplification may be enormous,
but its size does not enter a normalized rank.

\subsection{A schedule fixed before the discount}\label{sec:schedule}

A finite program enumerates the graphs. For each one it reports
the tests \eqref{eq:tests} in a fixed order, waits at least $3q$
steps after the last test, and then reports the reward. It moves
to the next graph only after the reward. Each report occupies
one step. Put $M_t=0$ at all other steps. If $t_i$ is the time of
the $i$th reward, then $t_i$ is computable and strictly increasing.

We specify the instruction model, since the time scale in this
construction is actual program time. We use finite control,
a fixed number of nonnegative integer counters and two word
registers. An instruction can increment a counter or branch on
its being zero, decrementing it on the positive branch. A register
can be reset to identity or multiplied on the right by one of
the four letters. A report instruction reads one of the expressions
\[
                  0,\qquad I-Y^2,\qquad (I+Y)(I+Z),\qquad I-Y
\]
on the registers. Every word in a test is built a letter at a
time, writing inverses in reverse order. The program never branches
on a register. Arbitrary computable enumeration is possible with
these counters \cite{Minsky}. Indeed a tape is represented by its
current symbol and two stacks. Encode a stack in a fixed base using
nonzero digits with the top digit least significant. Transfer to a
scratch counter in groups of the base to divide with remainder, and
transfer back with repeated increments for multiplication. These give
pop and push, with zero for the empty stack. All register and report
instructions can be separated into individual states. In particular,
the program is independent of $c$ below.

For every integer $c\ge3$ let $\lambda_i=(1-1/c)c^{-t_i}$ and set
\begin{equation}\label{eq:x}
                    x_{\KK}=1-\sum_{i\ge1}\lambda_i(1-z_i).
\end{equation}
The coefficients sum to at most one. For any four address signs
in dimension $h$ we have
\begin{equation}\label{eq:discount}
            (1-1/c)\sum_{t\ge0}c^{-t}d(M_t)
                      \ \ge\ h(1-x_{\KK}).
\end{equation}
Indeed, within a graph's group of reports the largest test rank
$\delta$ has coefficient at least $c^{3q}\lambda_i\ge3q\lambda_i$.
By Lemma~\ref{lem:test} this pays for the possible shortfall in the
reward rank below $h(1-z_i)$. Summing the groups proves the estimate.
Conversely for any finite horizon we can make all test ranks zero
and the reward ranks divided by $h$ arbitrarily close to $1-z_i$
for every group touched, by Lemma~\ref{lem:store}. The geometric tail
is uniform in the dimension.

\section{A finite test for zero on a counter}\label{sec:counter}

To realize the schedule by polynomial equations we need only one
piece of integer arithmetic. We include the construction adapted from
\cite[Sections~9--10]{GanzField}. Each counter of value $n$ will be
represented by the pair $(L^n,L^{-n})$. In this section $L$ denotes
an operator, distinct from the integer in \eqref{eq:packing}.

Take signs $A,B$ and orthogonal operators $L,R,V$ each given as
a product of two signs. Put $A_n=L^n A L^{-n}$. The finite relations are
\begin{equation}\label{eq:clock}
 \begin{aligned}
 AB&=-BA,&[A_1,B]&=0,&[R,L^2]&=[R,B]=0,\\
 RA_1R^{-1}&=A_3,&VLV^{-1}&=L^2,&[V,A]&=[V,B]=0 .
 \end{aligned}
\end{equation}
Use the polynomial
\[
             Z(C,C')=\tfrac12\big(I-(CAC')B(CAC')B\big).
\]

\begin{lemma}\label{lem:counter}
If the ranks of all residuals in \eqref{eq:clock} are at most
$\eta$, then for all $n\ge0$
\[
           d\big(Z(L^n,L^{-n})-\indicator_{n=0}I\big)
                             \le C_1(n+1)^2\eta .
\]
There are finite-dimensional models over $\Q$ of these sign
relations with relative errors tending to zero.
\end{lemma}
\begin{proof}
At zero use the anticommutation and the sign identities. For $n>0$
the left side is $a_n=d([A_n,B])$, by multiplication by invertible
matrices. We have $a_1\le\eta$. For odd $n=2j+1$ conjugate
$A_n=(L^2)^jA_1(L^2)^{-j}$ by $R$. Commuting through the two
powers and using the relation for $A_1$ costs at most $(2j+1)\eta$
in rank distance from $A_{n+2}$. The distance of $RBR^{-1}$
from $B$ is at most $\eta$. Thus
\[
             a_{n+2}\le a_n+2(n+1)\eta\quad(n\ \text{odd}).
\]
Conjugation by $V$ instead gives
$a_{2n}\le a_n+2(2n+2)\eta$ by replacing the $2n$ letters of
the two powers and the conjugates of $A,B$. Inversion preserves
rank distance on invertible matrices. First reach the odd part of
$n$ by increments of two, at quadratic total cost, then double,
at linear total cost.

For existence use permutations of $\Z[1/2]$ defined by
\[
 L(x)=x+1,\qquad V(x)=2x,\qquad
 R(x)=
 \begin{cases}
 x+2& x\ \text{an odd integer},\\
 x &\text{otherwise}.
 \end{cases}
\]
We construct finite nonempty subsets $F$ of the group generated by
these permutations such that
$|gF\setminus F|/|F|\to0$ for each generator and its inverse.
This is the finite-set form of the F{\o}lner condition \cite{Folner}.

For a fixed $m$ take all conjugates by $V^j$, $|j|\le m$, of $L,R$
and their inverses. They are translations, or translations restricted
to classes $2^j+2^{j+1}\Z$. Choose $a,b$ large enough that the shifts
lie in $2^{-a}\Z$ and all exceptional classes are unions of classes
modulo $2^b\Z$ in that lattice. Every element of the subgroup generated
by the finite list translates each such lattice class to another
and acts by one translation on the complement of the lattice.
The kernel of the permutation action on the finitely many lattice
classes has finite index and embeds by its translation amounts into
a finite product of copies of $2^{-a}\Z$. It is free abelian of finite
rank. Take a large box in a basis of this kernel and unite its left
translates by one representative of every coset. Left multiplication
by any listed element permutes cosets and shifts the corresponding
boxes by fixed kernel elements. Thus one obtains a finite set $F'$
with relative outgoing boundary at most $1/m$ for each listed element.
Now take
\[
                           F=\bigcup_{j=-m}^m V^j F'.
\]
The levels are disjoint. Every element of the subgroup used for $F'$
has bounded displacement on the dyadic rationals, whereas nonzero
powers of $V$ have unbounded displacement. The $L,R$ estimates
follow level by level, and the boundary for $V$ is confined to an
end level.

Complete the partial left actions on $F$ to permutations, using
their inverses for inverse letters. Outside a proportion tending
to zero, each fixed finite list of words follows the true actions
at every intermediate step, by a union bound. Attach to each basis
label $g\in F$ a bit string indexed by
$\{h^{-1}(0):h\in F\}$, using one basis vector per string and per label.
The three permutations act on $g$ alone. At label $g$, let $A$ flip
the bit at $g^{-1}(0)$ and $B$ multiply by $(-1)$ raised to that
bit. These are symmetric involutions. Conjugating by a word $W$
in the permutations moves the indicated site to $g^{-1}(W(0))$
on the good labels. Hence $L(0)\ne0$ gives $[A_1,B]=0$ there,
$RL(0)=L^3(0)$ gives the relation for $RA_1R^{-1}$, and $R,V$
fixing zero gives the required commutations at the origin.
The permutation identities $RL^2=L^2R$ and $VLV^{-1}=L^2$ hold
on the underlying infinite set. All residuals vanish on the span
of good labels and therefore have vanishing relative rank.
The permutations factor into signs as before.
\end{proof}

\section{One finite system for the infinite schedule}\label{sec:system}

In this section a configuration is a tuple of matrices. Only the
initial data and the update rule are imposed by finitely many
equations. No variable indexed by an unbounded time appears in the
system.

\subsection{Configurations and the update}

Use a tuple $\bx$ with the following entries.
\begin{itemize}
\item Its fixed entries are $A,B,L,R,V$ and the inverse operators
as needed in \eqref{eq:clock}, and the four individual address signs.
\item Each counter and each word register has two entries $(C,C')$.
Use two fresh signs $i,j$ to represent them as $(ij,ji)$. Thus
$C'=C^{-1}$ identically. Only the products occur in the tuple.
\item Each program state has an event given by a fresh sign.
\end{itemize}
The tuple is a list of polynomials in signs. Write $\bxz$ for the
initial tuple retaining the fixed entries, replacing each pair by
$(I,I)$, and setting the starting event to $I$ and every other
state event to zero.

Define a polynomial update $f$ on tuples. Fixed entries stay fixed.
Each branch has weight equal to its source event for an unconditional
step. For a conditional step multiply that event on the right by
$Z(C,C')$ or by $I-Z(C,C')$ on the zero or positive branch respectively.
The new event of a state is the sum of its incoming weights.
On each branch a counter changing by $e\in\{-1,0,1\}$ has proposed
pair $(L^eC,C'L^{-e})$. For a letter $s$ appended on the right
use $(Cs,sC')$, and for a reset use $(I,I)$. Unchanged pairs are
copied. Sum the proposed entries over all branches with the weights
on the left. The report polynomial $M(\bx)$ is the sum of state
events times their respective report expressions, again with events
on the left.

For given values of the fixed entries, let $\bxi$ be the
intended tuple after $t$ actual program steps, using exact counter
powers and register words and scalar state events. In particular
$M(\bxi)=M_t$ and $\mathbf X^{[0]}=\bxz$. No polynomial branch
condition is assumed exact in defining these intended tuples.

\begin{lemma}\label{lem:growth}
There is $b_0>1$, independent of the dimension and the discount, such
that $p_t=M\circ f^t$ has expression size $O(b_0^t)$ and
\begin{equation}\label{eq:iterate}
                       d(p_t(\bxz)-M_t)=O(b_0^t\eta)
\end{equation}
whenever the errors in \eqref{eq:clock} are at most $\eta$.
\end{lemma}
\begin{proof}
Use expression trees built by addition, scalar multiplication and
multiplication. Substitution of $f$ expands size by at most a fixed
factor, since there are finitely many coordinates. The counter
values after $t$ steps are at most $t$. By Lemma~\ref{lem:counter}
the maximum coordinate error from $f(\bxi)$ to
$\mathbf X^{[t+1]}$ is at most $C_2(t+1)^2\eta$. The update is
Lipschitz with a fixed constant $a$ for maximum coordinate rank
distance by \eqref{eq:rankmetric}. Starting with zero error,
the error after $t$ updates is bounded by
$C_2\eta\sum_{j<t}a^{t-1-j}(j+1)^2$. Applying the fixed report
polynomial changes this bound by a constant factor. Choose $b_0$
larger than the size expansion factor, $a$ and $1$.
\end{proof}

\subsection{The finite equations}

Choose once and for all an integer $c>b_0$ with $c\ge3$.
This now fixes $x_{\KK}$ in \eqref{eq:x}. Introduce an event $P$
and set $T=I-P$. Include the clock equations \eqref{eq:clock}
and for each tuple entry $Y$ with initial entry $Y^0$ impose
\begin{equation}\label{eq:root}
                      [P,Y]=0,\qquad PY=PY^0 .
\end{equation}
Take $c$ further events $Q_j$ with
$Q_jQ_k=0$ for $j\ne k$ and $\sum_{j=1}^cQ_j=I$.
Set $U_j=u_jv_jT$ for fresh signs $u_j,v_j$. Impose
\begin{align}
 U_j&=Q_jU_jT,& U_j^*U_j&=T,& U_jU_j^*&=Q_j,\label{eq:copies}\\
             \Phi(Y)&=f_Y(\bx)
             &&\text{for each tuple entry }Y,
             &\Phi(H)&=\sum_{j=1}^cU_j H U_j^* .
             \label{eq:transition}
\end{align}
Here $f_Y$ denotes the coordinate of $f$ at $Y$. Finally for a
new distinguished event $E$ impose
\begin{equation}\label{eq:read}
                             M(\bx)E=0 .
\end{equation}
The event $P$, the copying operators and $E$ are outside the tuple.
All equations are polynomials in finitely many signs over $\Z[1/2]$.
Taking adjoints costs no further error.

\subsection{Accounting for the two diagonal blocks}\label{sec:blocks}

Let $\eta$ now be the maximum residual rank for this entire system
on a $D$-dimensional space. All constants in what follows can depend
on the program and $c$, but are uniform in $D,t,\eta$ and the
assignment. For matrices of the same size write $A\simeq_s B$ when
$d(A-B)=O(s)$ with this convention.

\begin{lemma}\label{lem:copy}
For every matrix $H$ one has
\[
              d(\Phi(H))=c\,d(THT)+O(\eta),\qquad
              d(T)=D/c+O(\eta).
\]
For every polynomial expression $q$ of size $\ell$ in tuple entries,
\begin{align}
 \Phi(q(\bx))&\simeq_{\ell\eta}q(f(\bx)),\label{eq:hom}\\
 Pq(\bx)P&\simeq_{\ell\eta}Pq(\bxz)P,\label{eq:compression}\\
 d(q(\bx))&=d(Pq(\bx)P)+d(Tq(\bx)T)+O(\ell\eta).
 \label{eq:splitting}
\end{align}
\end{lemma}
\begin{proof}
Let $U$ be the block row with blocks $U_j$ and let $\widehat T$
have $c$ diagonal blocks all equal to $T$. We have
\[
 U\widehat T=U,\qquad UU^*\simeq_\eta I,\qquad
                            U^*U\simeq_\eta\widehat T .
\]
The last estimate uses $U_j^*U_k\simeq_\eta U_j^*Q_jQ_kU_k$
for $j\ne k$ and the fact that there are only $c^2$ blocks.
With $\widehat H$ the block diagonal repetition of $THT$,
$\Phi(H)=U\widehat H U^*$. Thus its rank is at most $d(\widehat H)$,
and multiplication on the left and right by $U^*,U$ recovers
$\widehat H$ up to rank $O(\eta)$. This proves the rank formula,
and $H=I$ gives the dimension formula.

By \eqref{eq:root} each entry differs by rank $O(\eta)$ from its
block diagonal relative to $P,T$. The same holds for initial
entries, since each is fixed or scalar. Replace all entries inside
$q$ by their block diagonals, at total cost $O(\ell\eta)$ by
\eqref{eq:rankmetric}. This proves \eqref{eq:splitting}. On the
$P$-block the corresponding initial entries agree to rank $O(\eta)$
by \eqref{eq:root}, proving \eqref{eq:compression}.

For block diagonal $A_0,B_0$ we have
$\Phi(A_0)\Phi(B_0)\simeq_\eta\Phi(A_0B_0)$ by the estimate for
$U^*U$. This is where it is necessary to remove the off-diagonal
blocks first. The map is linear, takes $I$ to $I$ up to $O(\eta)$,
and increases rank distance by at most $c$. Applying the product
estimate at each internal multiplication of the block diagonal
expression gives the expression on the images of its entries,
at cost $O(\ell\eta)$. Each image is within $O(\eta)$ of the required
coordinate of $f(\bx)$ by \eqref{eq:transition}. This proves
\eqref{eq:hom}.
\end{proof}

\subsection{A single assignment at the root}

Compress the four address signs to $\im P$. Each compressed operator
is symmetric and its square differs from identity there by rank
$O(\eta)$, since the off-diagonal blocks have rank $O(\eta)$.
As in Lemma~\ref{lem:test} retain it on the kernel of the square
defect and extend by identity on the orthogonal complement.
Write $M_t^P$ for the time-$t$ report on these four repaired signs.
All reports use the same repairs. The induced form on the root is
positive definite, so the estimates of Section~\ref{sec:storage}
apply, using Lemma~\ref{lem:four} if necessary. When the root is
zero-dimensional all these ranks are zero.

Let $r_t=d(p_t(\bx))$. Lemmas~\ref{lem:growth} and \ref{lem:copy}
give
\begin{align*}
 d(Pp_t(\bx)P)&=d(M_t^P)+O(b_0^t\eta),\\
 c\,d(Tp_t(\bx)T)&=r_{t+1}+O(b_0^t\eta).
\end{align*}
Indeed for the first identity pass to $p_t(\bxz)$ by
\eqref{eq:compression}, then to $M_t$ by \eqref{eq:iterate}.
The actual register words use at most $t$ letters each, so passing
to their repaired compressions costs $O((t+1)\eta)$ by block diagonal
replacement. For the second use \eqref{eq:hom} and
$p_t\circ f=p_{t+1}$. Consequently \eqref{eq:splitting} gives
\[
                      r_t=d(M_t^P)+c^{-1}r_{t+1}+O(b_0^t\eta).
\]
Iterate to time $m$. The final remainder is at most $D c^{-m}$ and
the sum of the error bounds is $O(\eta)\sum_{t<m}(b_0/c)^t=O(\eta)$.
Taking the limit for this fixed assignment yields
\begin{equation}\label{eq:series}
 \begin{aligned}
 r_0&=\sum_{t\ge0}c^{-t}d(M_t^P)+O(\eta)\\
    &\ge \frac{d(P)}{1-1/c}(1-x_{\KK})-O(\eta)
     \ \ge\ D(1-x_{\KK})-O(\eta),
 \end{aligned}
\end{equation}
using \eqref{eq:discount} and $d(P)=(1-1/c)D+O(\eta)$.
Since the rank of $M(\bx)$ on $\im E$ is at most $\eta$ by
\eqref{eq:read}, we conclude
\[
                     d(E)\le D-r_0+\eta\le x_{\KK}D+O(\eta).
\]
This is part~1 of Proposition~\ref{prop:compiler}. The proof
never supposes that a finite exact solution to the copying equations
exists.

\section{Finite models reaching the estimate}\label{sec:levels}

Fix a horizon $m\ge2$. Use Lemmas~\ref{lem:test} and \ref{lem:store}
to choose four address signs simultaneously realizing the groups
touched before $m$. For each group choose an equal-rank representation
whose common rank fraction differs from $z_i$ by at most $1/m$.
Take the tensor product of this space with a rational model of
Lemma~\ref{lem:counter}. The counter and address operators act on
their respective factors. Write $h$ for the common dimension after
this operation. Every prescribed test vanishes and the reward reports
have the same normalized ranks as before taking the tensor product.
Choose the counter model with relative error so small that the
relative rank error in every intended update before $m$ is at most
$1/m$. This is possible because the bound for an individual update
is $C_2(t+1)^2$ times the counter error. The choice is made separately
for each finite horizon.

Use levels $t=0,\ldots,m-1$ with $c^{m-1-t}$ copies of this common
space at level $t$, giving dimension
\[
                   D_m=h(1+c+\cdots+c^{m-1}).
\]
On level $t$ put the intended configuration $\bxi$. Every counter
or register pair is an orthogonal operator and its inverse, hence
is represented by two signs by the factorization in
Lemma~\ref{lem:test}. Choose these factors separately on each block
and take direct sums. The state events are scalar on the blocks.
All equations \eqref{eq:root} hold exactly with $P$ the projection
onto level zero.

For each $t<m-1$ split level $t$ into $c$ groups of copies of
level $t+1$. Let $U_j$ map every copy at positive level to its match
in group $j$ one level earlier and vanish on level zero. This is a
partial coordinate permutation whose domain is $\im T$. Extend it
to a permutation of the entire basis and factor that permutation
into two involutive permutations. This realizes the prescribed form
$u_jv_jT$. Let $Q_j$ be the corresponding range projection. Then
\eqref{eq:copies} and mutual orthogonality are exact. Their sum
misses just the last level, of relative dimension $h/D_m\to0$.
On level $t<m-1$ the map $\Phi$ reads the tuple at $t+1$. Thus
\eqref{eq:transition} has relative errors at most $1/m+h/D_m$.
The clock equations have the relative errors of the chosen model.

Give $E$ the value $I$ except at reward times, where its value is
$(I+J)/2$ for the corresponding addressed sign. All other reports
vanish, and $(I-J)(I+J)=0$ at rewards, so \eqref{eq:read} holds
exactly. Level $t$ has relative dimension
$(1-1/c)c^{-t}/(1-c^{-m})$. It follows that
\[
 \frac{d(E)}{D_m}
 =1-\frac{1}{1-c^{-m}}
       \sum_{t_i<m}\lambda_i\left(1-z_i+e_{i,m}\right),
                \qquad 0\le e_{i,m}\le1/m.
\]
This tends to $x_{\KK}$. Only finitely many representations were
used at each $m$. The bound on the omitted weight is $c^{-m}$,
independent of their dimensions.

Part~2 of Proposition~\ref{prop:compiler} now holds, and that
proposition gives \eqref{eq:packing}. Put $U=A(B)$ in
Lemma~\ref{lem:layers} to obtain \eqref{eq:rank}. By realification
both identities extend to $\C$ without any change of graph.

\section{Recovering the sequence and joining the graphs}\label{sec:degree}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:sequence}]
The sum $\sum_i\lambda_i$ is computable, since $t_i\ge i-1$ and
the tail after index $j$ is at most $c^{-j}$. From either value
in \eqref{eq:packing}--\eqref{eq:rank} one can approximate
\[
                  S=\sum_i\lambda_i z_i
                     =\pK(B)-L-1+\sum_i\lambda_i.
\]
Each $z_i$ admits uniform increasing rational approximations in
$[0,1]$ by Section~\ref{sec:gap}. Use simultaneous finite lower sums,
extending the index cutoff and improving all approximations. For a
given $i$ and rational $\delta>0$, search until the cutoff includes
$i$ and an upper estimate for $S$ from the oracle exceeds the lower
sum by less than $\lambda_i\delta$. This search terminates. Every
unaccounted contribution is nonnegative, so the approximation to
$z_i$ then has error less than $\delta$. Using
$z_i\ge1/|V(G_i)|$ we may clip the lower estimate to this bound
and invert, losing at most the factor $|V(G_i)|^2$ in error.
Conversely an oracle for the family evaluates either series to
any required accuracy by the same tail bound. The fixed integers
in the formulas are constants of the reductions.
\end{proof}

One cannot in general recover arbitrary bounded summands from a
computable list of positive coefficients and an oracle for their
weighted sum. The one-sided approximations above make recovery
possible without extracting digits or avoiding carries.

\begin{lemma}\label{lem:join}
Write $G\sqcup H$ for disjoint union and $G\vee H$ for the graph
obtained by adding every edge between the two components. Then
\[
\begin{array}{ll}
 \xiK(G\sqcup H)=\max(\xiK(G),\xiK(H)),&
 \pK(G\sqcup H)=\pK(G)+\pK(H),\\[2pt]
 \xiK(G\vee H)=\xiK(G)+\xiK(H),&
 \pK(G\vee H)=\max(\pK(G),\pK(H)).
\end{array}
\]
\end{lemma}
\begin{proof}
For a disjoint union the necessary bounds follow by restricting a
representation. For rank, amplify two representations to equal common
ranks by direct sums and embed the smaller ambient space into the
larger. For packing, amplify to equal dimensions and use the same
ambient space. Taking limits proves the first line.

In a join the spans of the spaces used by the two factors are
orthogonal. Restricting to these spans, with Lemma~\ref{lem:four}
over $\Q$, shows that the rank ratio is at least the sum and
the packing value at most a weighted average of the two suprema,
with unused dimension contributing zero. A zero span contributes
nothing to a packing. Conversely put equal-rank representations
of matching ranks in orthogonal summands, or use a packing on
one factor and zero projections on the other.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use a standard effective enumeration of all nonempty finite simple
graphs in Theorem~\ref{thm:sequence}. Their ranks have degree $\hop$
as a family by Proposition~\ref{prop:gap} and Lemma~\ref{lem:layers}.
Hence $\xiK(U)$ and $\pK(B)$ each have that degree. Choose an integer
$a>|V(U)|+1$, let $I_a$ denote the edgeless graph on $a$ vertices,
and put
\[
                              W=U\vee(B\sqcup I_a).
\]
There are nonadjacent vertices among the new isolates, and every
pair on one side of the join has a common neighbor on the other.
Thus $W$ is connected of diameter two. Lemma~\ref{lem:join} gives
\[
               \pK(W)=a+\pK(B),\qquad
               \xiK(W)=\xiK(U)+\xiK(B).
\]
For the first identity use $\pK(U)\le |V(U)|$, and for the second
use $\xiK(B)\ge1$. Both summands in the second identity are upper
semicomputable. An oracle for their sum supplies lower estimates
converging to that sum. Wait until the two upper approximations
together exceed such a lower estimate by less than the desired
error. Each separate upper approximation is then within the error.
This recovers $\xiK(U)$ from $\xiK(W)$. The uniform upper degree
bound is already known. Every real algebraic number is computable
by isolation of roots, and every finite witness gives a rational
ratio. This proves all assertions.
\end{proof}

\section{Dimension and precision}\label{sec:dimension}

For the graph $W$, write $u_D$ for the least equal-rank ratio in
dimension at most $D$ over $\R$, and $\ell_D$ for the greatest
packing value in dimension at most $D$. Begin at $D\ge |V(W)|$,
so both sets are nonempty. Only finitely many dimension and rank
lists need to be tested, and each test is a real algebraic decision
problem. Thus $u_D$ and $\ell_D$ are computable rationals, decreasing
and increasing respectively toward $\xi_{\R}(W)$ and
$\alpha_{\mathrm p,\R}(W)$. The same reasoning works for complex
matrices by using real and imaginary coordinates.

\begin{corollary}\label{cor:dimension}
For either optimization on $W$ over $\R$ or $\C$, the function of
$m$ giving the least ambient dimension of a witness within $2^{-m}$
of the optimum has Turing degree $\hop$. Every function bounding it
from above computes the halting problem. Over $\Q$ the same statements
hold for the least combined bound on dimension and the absolute
numerators and positive denominators of entries of all projections
in reduced form.
\end{corollary}
\begin{proof}
Given any such bound, optimize over the bounded range to approximate
the limit. In the rational case one has a finite search. Conversely,
a halting oracle computes the limit. Comparison with each bounded
optimum at tolerance $2^{-m}$ is decidable using successive
approximations because the limit is irrational and all candidate
thresholds are rational. Search for the first successful bound.
\end{proof}

The rational conclusion deliberately includes entry height. Fixed
dimension alone does not give the finite rational search used here.
For the real and complex cases the corollary rules out even an
eventual computable upper bound, since a finite number of exceptions
could be absorbed into a constant. The stronger eventual statement
requires the extra construction of Section~\ref{sec:rate}.

A related obstruction applies to one-sided certificates. No effective
procedure can enumerate valid rational lower bounds for $\xiK(W)$
with supremum $\xiK(W)$. If there were one, combining these bounds
with the elementary upper approximations would compute the value.
The dual assertion holds for upper bounds on $\pK(W)$. This applies
to certificates with any effectively checkable proof relation
whose conclusions are sound in the finite-dimensional model.

\section{Block fits and a quantitative inertia bound}\label{sec:inertia}

For a graph $F$, a block fit of size $m$ has diagonal blocks $I_m$
and zero blocks at distinct nonadjacent vertex pairs. The fractional
Haemers bound takes the infimum of rank divided by $m$ over these
fits \cite{BukhCox}. If one imposes positive semidefiniteness, the
infimum is $p=\xiK(\overline F)$. Indeed the Gram matrix of isometric
frames for the projection images is a fit, and a Gram factorization
of a fit gives such frames in dimension equal to the rank. Over
$\Q$ use four copies in both directions by Lemma~\ref{lem:four},
applied in the reverse direction to the quotient by the radical
of the fitting form. The convention here allows additional zero
blocks on edges. See \cite{HPRS} for the relation to faithful
representations.

\begin{proposition}\label{prop:inertia}
Let a symmetric fit, Hermitian over $\C$, have rank $r$ and negative
index $j$. If $j<m$ then
\[
                         p\le\frac{r-j}{m-j}.
\]
In particular if $p>1$, for every $j$ we have
\[
                    \frac jm\ \ge\ \frac{p-r/m}{p-1}.
\]
The infimum of $\liminf r/m$ over sequences with $m\to\infty$
and $j=o(m)$ equals $p$.
\end{proposition}
\begin{proof}
Remove the radical and use a basis in which the form is an orthogonal
sum of a positive space of dimension $r-j$ and a negative space of
dimension $j$. Rational diagonalization suffices over $\Q$. Each
block gives a map from a standard $m$-space preserving its positive
form by the identity diagonal. Its composite with projection onto
the negative space has kernel of dimension at least $m-j$.
Restrict to that many dimensions in each kernel. The resulting
spaces in the positive summand are still orthogonal on the required
pairs. Apply Lemma~\ref{lem:four} when necessary. This proves the
first assertion. Rearrangement gives the second for $j<m$, and
for $j\ge m$ it follows from $r\ge m$. The lower bound in the last
claim follows by taking limits. For the upper bound repeat positive
semidefinite witnesses sufficiently many times as their ratios
approach $p$.
\end{proof}

Taking $F=\overline W$ gives the same halting degree with this
asymptotically vanishing allowance for negative directions. The game
argument uses positivity twice, in converting a zero trace into a
zero product and in summing probabilities of missing answers. Neither
operation is justified for arbitrary idempotents. This proof leaves
open the existence of a finite graph with noncomputable unrestricted
rational fractional Haemers bound.

\section{A binary test on a variable subspace}\label{sec:binary}

To pass from the halting degree to a prescribed degree, we change
what is reported at each stage of the computation. The distinction
can be seen without matrices. Suppose a program produces instances
whose costs $a_i$ satisfy
\[
              a_i=0\quad(i\in A),\qquad
              \tfrac12\le a_i\le1\quad(i\notin A).
\]
An oracle for membership in $A$ may have no way to approximate
the $a_i$ on the second branch. For example one could take $A$
empty and put information about an arbitrary set in the choice
between $1/2$ and $1$. The passage from a family to a single real in
Theorem~\ref{thm:sequence} preserves this extra information. We
need a replacement for the cost which depends only on the branch.

Recall the graph $H$ of Proposition~\ref{prop:gap}. Its vertices
are divided into $v$ question classes, denoted
$\mathcal C_1,\ldots,\mathcal C_v$. A class can be empty. Each
nonempty class is a clique. Write $q=|V(H)|$ and fix an ordering
of each class. The dummy question ensures $q\ge1$. In the
halting case there is a rational packing in which every class
sums to identity. In the nonhalting case the sum of the ranks of
any packing is at most $(v-1/2)$ times its dimension. We will
use only these two facts and the list of classes. Neither the
distribution of tests in the game nor a winning probability
appears in the finite matrix equations.

\subsection{An active subspace}

Allow a projection $P$ to specify the part of the space on which
measurements must be complete. Each vertex has a projection $P_a$.
The intended conditions are
\begin{equation}\label{eq:intended}
 (I-P)P_a=0,\qquad P_aP_b=0\quad(ab\in E(H)),\qquad
                     \sum_{a\in\mathcal C_x}P_a=P .
\end{equation}
The first condition places the image of each $P_a$ in $\im P$.
Taking adjoints then gives $P_aP=P_a$ as well. When $P$ is nonzero,
restriction to the positive definite space $\im P$ gives a packing
whose value equals $v$. Thus in the negative case $P$ must vanish
in any exact solution. The assignment with every projection zero
is always possible.

There are two obstacles to simply using \eqref{eq:intended}.
The lengths of the sums are unbounded as the machine varies, while
the program must report a polynomial of bounded size. Also, a
zero-set argument on exact solutions gives no information about
the relative ranks obtainable when the equations are slightly
violated. We resolve both issues with the following explicit list
of tests.

\begin{definition}[Binary tests]\label{def:binarytests}
Use a separate orthogonal word $J$ for the active space, one word
$J_a$ per vertex, and a further word for each proper nonempty
prefix of each question class. For a word $Y$ put
\[
                         e(Y)=\tfrac12(I+Y).
\]
Initially this need not be an idempotent. Set $P=e(J)$,
$P_a=e(J_a)$. For a class $a_1,\ldots,a_s$ of positive size use
$B_0=0$, $B_s=P$, and $B_j=e(Y_j)$ for its prefix words
$1\le j<s$. Here the $B_j$ are local to the class.
The list consists of the following matrices.
\begin{enumerate}
\item The square defect $I-Y^2$ of every word used, including $J$.
\item The containment defect $(I-P)P_a$ at every vertex.
\item The product $P_aP_b$ at every oriented edge.
\item For a nonempty class, the $s$ differences
\[
                        B_{j-1}+P_{a_j}-B_j,\qquad 1\le j\le s.
\]
For an empty class use the single matrix $P$.
\end{enumerate}
The reward report is $I-J$, as in the single graph test.
Every test is an evaluation of a member of a fixed finite list
of polynomial expressions on at most three word registers.
\end{definition}

Taking a separate prefix word for each partial sum has a useful
feature. If a full class is represented by projections with
orthogonal images, every partial sum is itself a projection.
The word for it can then be a single sign. No test involving a
variable number of factors is needed. Empty classes cause no
exception to the rule that an inactive assignment satisfies all
tests.

\begin{lemma}[Binary loss estimate]\label{lem:binaryloss}
Let $\chi$ be $1$ on a halting input and $0$ otherwise. In a
positive definite space of dimension $h$, for any orthogonal words
as in Definition~\ref{def:binarytests} let $\delta$ be the maximum
rank of the listed tests. Then
\begin{equation}\label{eq:binaryloss}
        h-d(I-J)\ \le\ h\chi+C_H\delta,\qquad
        C_H=1+2(4q+2v+3q^2).
\end{equation}
There are assignments by signs with every test zero and
$d(I-J)=h(1-\chi)$ over $\Q$ and over $\R$, in some positive
dimension depending on the instance.
\end{lemma}
\begin{proof}
For every word $Y$ keep it on $\ker(I-Y^2)$ and extend by identity
on its orthogonal complement. This gives a sign at rank distance
at most $\delta$. Put a hat on each resulting projection. Then
\[
   h-d(I-J)\ \le\ d(\widehat P)+\delta,\qquad
   d\big((I-\widehat P)\widehat P_a\big)\le3\delta,\qquad
   d(\widehat P_a\widehat P_b)\le3\delta\quad(ab\in E(H)).
\]
In the first inequality use $d(\widehat P)=h-d(I-\widehat J)$.
For each prefix equation the new residual has rank at most
$4\delta$, by the original bound and at most three replacements.
Telescoping within a class of size $s>0$ yields
\begin{equation}\label{eq:class}
        d\left(\sum_{a\in\mathcal C_x}\widehat P_a-\widehat P\right)
                                                        \le4s\delta .
\end{equation}
For an empty class $d(\widehat P)\le2\delta$. By subadditivity
of rank, with $r=d(\widehat P)$, we get
\[
                    \sum_a d(\widehat P_a)
                          \ge vr-(4q+2v)\delta .
\]
This estimate does not use pairwise orthogonality of the repaired
family. Those products still have small errors.

For each vertex retain the subspace
\[
              V_a=\im\widehat P_a\cap\im\widehat P
                     \cap\!\!\bigcap_{b\sim a}\ker\widehat P_b.
\]
Containment and the incident edge estimates bound the lost
dimension by $3(1+\deg_H(a))\delta\le3q\delta$. For adjacent
vertices these spaces are orthogonal. Consequently
\begin{equation}\label{eq:budgetbinary}
                  \sum_a\dim V_a
                    \ge vr-(4q+2v+3q^2)\delta .
\end{equation}
If $\chi=0$ and $r>0$, the spaces form a packing in dimension
$r$, with the possible rational change of form handled by
Lemma~\ref{lem:four}. Thus the left side is at most $(v-1/2)r$.
This implies $r\le2(4q+2v+3q^2)\delta$, also true when $r=0$.
Combining with the first rank estimate proves \eqref{eq:binaryloss}.
For $\chi=1$ the inequality is immediate from $d(I-J)\ge0$.

If $\chi=1$, use the rational projective measurements in the
completeness case of Proposition~\ref{prop:gap}. Set $P=I$ and
take all prefix projections to be the corresponding sums.
The word realizing each projection $D$ is prescribed to be
$2D-I$. If $\chi=0$, set every projection to zero, using word
$-I$ at every address. In either case the required equality
holds. The argument for existence of these assignments involves
a case distinction. The program producing the tests does not
have to decide which case holds.
\end{proof}

\subsection{A test with an explicit inactive branch}

For example, consider two distinct questions with a single answer
each and a test rejecting that pair. The graph is an edge. Write
$P_1,P_2$ for the two event matrices and $P$ for the active one.
The only class differences are $P_1-P$ and $P_2-P$.
For actual projections, if these differences and $P_1P_2$ have
rank at most $\delta$, then
\[
  d(P)=d(P^2)
       \le d(P^2-P_1P)+d(P_1P-P_1P_2)+d(P_1P_2)
       \le 3\delta .
\]
Thus making the active space large incurs a cost on the same
scale, even when the violations are concentrated in different
directions. The general estimate uses total lost dimension to
obtain the same type of conclusion for a bounded gap on arbitrary
graphs. Its constant depends on the question list. A single
time-independent penalty of that size would not work for every
graph in an infinite schedule using this estimate.

\subsection{Paying the variable cost by delay}

Let $A\subseteq\{1,2,\ldots\}$ be c.e. Fix an enumerating program
and form, for each $i$, a machine which waits for $i$ to appear.
Apply the finite game reduction to its description.
All this is a computable operation on the description, including
when the machine waits forever. Let $H_i$ be the resulting graph,
with its question classes. Allocate a new address for every
word occurring in the tests for $H_i$. Use the address words
of \eqref{eq:address}. In any assignment to the four signs
these are orthogonal, so Lemma~\ref{lem:binaryloss} applies
without assuming they are involutive.

The program now uses three word registers. For each $i$ it
reports all the tests, leaves at least $C_{H_i}$ steps between
the last test and the reward, and reports $I-J_i$ at time $t_i$.
The times are strictly increasing and computable. An idle
step uses zero as a report. When $c\ge3$, the coefficient of
the largest test rank for this instance is at least
$c^{C_{H_i}}\lambda_i\ge C_{H_i}\lambda_i$. Write
$\chi_i=\indicator_{i\in A}$. For every assignment in dimension $h$
we obtain
\begin{equation}\label{eq:bitdiscount}
        (1-1/c)\sum_{t\ge0}c^{-t}d(M_t)
                               \ \ge\ h\sum_{i\ge1}\lambda_i(1-\chi_i).
\end{equation}
Indeed the reward contributes at least
$\lambda_i(h(1-\chi_i)-C_{H_i}\delta)$ and the tests supply
the last term with the opposite sign. Terms outside the groups
are nonnegative. At every finite horizon the zero-error assignments
from Lemma~\ref{lem:binaryloss} can be realized simultaneously,
using direct sums to equalize the dimensions and then
Lemma~\ref{lem:store}. The reward ranks in these assignments
are exact, including for a partial last group whose reward has
not yet occurred.

This schedule is compatible with the finite equations of
Section~\ref{sec:system}. Each letter in a word register uses one
program step. Each test involves a bounded number of register
occurrences. Thus even the expressions for the actual reports
expanded in the four fixed signs have size $O(t+1)$ at time $t$.
The constants in the one-step update bound concern the fixed
instruction types. The large number of vertices and prefix
equations only increases the number of steps taken before a reward.
There is no factor depending on $H_i$ in the growth base of
Lemma~\ref{lem:growth}.

\section{Removing the contribution of idle times}\label{sec:calibrate}

We will prove a version which handles a fixed finite number of
sets with a common clock. We use positive indices throughout,
translating sets of nonnegative integers by one when necessary.

\begin{theorem}[Calibrated series]\label{thm:series}
Given indices of c.e.\ sets $A_1,\ldots,A_r$, $r\ge1$, one can
effectively find an integer $c\ge3$, a computable strictly increasing
sequence of positive integers $t_i$, and graphs $B_j,U_j$ with
integers $b_j,u_j$ such that
\begin{equation}\label{eq:targetseries}
 \begin{aligned}
    \omega_i&=(1-1/c)c^{-t_i},&
    \sigma_j&=\sum_{n\in A_j}\omega_{r(n-1)+j},\\
    \pK(B_j)&=b_j+\sigma_j,&
    \xiK(U_j)&=u_j-\sigma_j\qquad (1\le j\le r).
 \end{aligned}
\end{equation}
The equalities hold over $\Q,\R,\C$. The program may be chosen to
satisfy
\begin{equation}\label{eq:lacunary}
                     \frac{t_{i+1}}{t_i+1}\longrightarrow\infty .
\end{equation}
All series have computable bounds on the tails of their positive
weights, independently of the sets.
\end{theorem}

The indices occupied by the $j$th series are in a single
congruence class modulo $r$. This separation concerns actual
readings of the program. We will have no formula making the
times $t_i$ themselves an arithmetic progression. The order and
their common scaling are what we need.

\subsection{Why a second event is needed}

Consider first one set. If we used $E$ alone with the binary
schedule of Section~\ref{sec:binary}, its limiting optimal
fraction would be
\begin{equation}\label{eq:uncalibrated}
                 1-\sum_i\omega_i+\sum_{i\in A}\omega_i.
\end{equation}
In fact every idle step and every test with zero rank gives the
entire space to $E$ in the realizing assignments. The middle term
in \eqref{eq:uncalibrated} depends on the time schedule, even when
$A$ is empty. A long delay without a reward changes this offset.
A correction by a graph of a known integer rank cannot remove it.

To correct the offset inside the matrix system, let $\mathcal R$
be the set of program states dedicated to reward reports, and put
\[
                 q_{\mathcal R}(\bx)=\sum_{s\in\mathcal R}P_s ,
\]
where $P_s$ is the state event. Use a fresh event $F$ and impose
\begin{equation}\label{eq:cal}
                         F=q_{\mathcal R}(\bx).
\end{equation}
No partition condition is imposed on the state events of an
arbitrary assignment. In particular the right side need not
itself be a projection. The equation is just one additional
polynomial constraint. It is exact on the intended levels of
Section~\ref{sec:levels}, where precisely one state is active.

\begin{lemma}[Rank of the clock event]\label{lem:cal}
For the enlarged system, if the maximum rank error is $\eta$ then
\[
                        d(F)= D\sum_i\omega_i+O(\eta).
\]
The same estimate holds for a chosen subset of the rewards marked
by a fixed set of states, with the corresponding subseries.
\end{lemma}
\begin{proof}
Repeat the recurrence with the polynomial
$p'_t=q_{\mathcal R}\circ f^t$. Enlarge the base $b_0$ of
Lemma~\ref{lem:growth} before choosing $c$ if necessary.
At the intended configuration at time $t$ the report is
$\rho_t I$ with $\rho_t\in\{0,1\}$ indicating a marked reward.
The one-step estimates and expression sizes are identical in form,
since $q_{\mathcal R}$ is a fixed polynomial. In particular, with
$r'_t=d(p'_t(\bx))$,
\[
               r'_t=\rho_t d(P)+c^{-1}r'_{t+1}+O(b_0^t\eta).
\]
Here $P$ is the root event of \eqref{eq:root}. The root calculation
uses \eqref{eq:iterate} for the new report and compression by $P$.
The target on the intended configuration is scalar, so the step
of repairing the four address signs is unnecessary. Iterating and
using \eqref{eq:cal} gives
\[
        d(F)=d(P)\sum_{t\ge0}\rho_t c^{-t}+O(\eta)
             = D(1-1/c)\sum_{t\ge0}\rho_t c^{-t}+O(\eta).
\]
The infinite sum multiplying the $O(\eta)$ error in $d(P)$ is
bounded by $c/(c-1)$. This proves the assertion.
\end{proof}

\begin{lemma}[Adding the two rank contributions]\label{lem:sum}
In Proposition~\ref{prop:compiler} one may replace the single
distinguished rank by any fixed finite sum
\[
                            \sum_{a=1}^s m_a d(E_a)
\]
of event ranks with positive integer coefficients and replace
$x_{\KK}\in[0,1]$ by $x_{\KK}\in[0,\sum_a m_a]$. In the
second hypothesis the normalized sum must converge to $x_{\KK}$
on a common sequence of assignments.
\end{lemma}
\begin{proof}
Use one binary partition for each distinguished event. Every
extension in the proof of Proposition~\ref{prop:compiler} repeats
the old signs diagonally by the same multiplicity. The normalized
sum is therefore unchanged. In a partial partition the sum is at
most $x_{\KK}D+CC_0\Delta$ by the assumed estimate for the sum.
Give the corresponding positive parts $m_a$ additional units of
weight, adding these increases if a part occurs more than once.
The lifting argument changes each rank by $o(D')$, hence also
changes the fixed weighted sum by $o(D')$. The integer
$K>CC_0$ and the same independent-copy replacement give a single
graph. We need no assertion about the separate optimality of
the $E_a$ in different assignments.
\end{proof}

For one set take the two ranks $d(E)+d(F)$. By \eqref{eq:bitdiscount},
the proof of \eqref{eq:series} gives
\[
                   d(E)\le D\left(1-\sum_i\omega_i(1-\chi_i)\right)
                           +O(\eta).
\]
Lemma~\ref{lem:cal} yields
\begin{equation}\label{eq:calibrated}
              d(E)+d(F)\le D\left(1+\sum_{i\in A}\omega_i\right)
                             +O(\eta).
\end{equation}
The two contributions overlap on the same subspace at successful
rewards. There is no requirement that $E$ and $F$ be orthogonal.
The sum of ranks, rather than the rank of a sum, is essential here.

In the finite models from Section~\ref{sec:levels}, at every
nonreward time $E=I$ and $F=0$. At an unsuccessful reward
$E=0$ and $F=I$. At a successful reward both are $I$.
Consequently their total rank normalized by $D_m$ is exactly
\[
                1+\frac{1}{1-c^{-m}}
                     \sum_{\substack{i\in A\\t_i<m}}\omega_i .
\]
This approaches the upper bound in \eqref{eq:calibrated}. In
particular a successful reward of arbitrarily small weight
cannot introduce a compensating error in the deterministic
clock correction.

\subsection{Synchronizing finitely many coordinates}

At global stage $i=r(n-1)+j$, the program generates the machine
waiting for $n$ to appear in $A_j$ and processes its binary tests.
The integers $r$ and all program descriptions are fixed finite data.
We distinguish $r$ types of reward states in the finite control.
For output coordinate $j$ retain the same entire program, all tests
and all register changes. Its report at a reward of type $j$ is
$I-J_i$. At every other reward the report is zero. Its event $F$
uses just the type $j$ states. The full program is unchanged by
these choices of polynomials. They are used to define separate
systems indexed by the desired output, all running at the same
times.

For the upper estimate, penalties at stages of another type contribute
a nonnegative amount to the report rank. Dropping their contribution
preserves the lower bound on that rank. The desired analogue of
\eqref{eq:bitdiscount} has just the terms of type $j$ on the
right. For the finite models inactive assignments to the other
types satisfy all their tests. Equivalently we can choose optimal
assignments at all stages together, since none of the addresses are
reused across stages. Thus the equality case in the limit is valid
with $\sigma_j$ in place of the one-set sum.

Choose $c$ above the finitely many growth bases. Lemma~\ref{lem:sum}
gives $\pK(B_j)=b_j+\sigma_j$, with $b_j=K_j b'_j+1$
where $b'_j$ counts partitions in that system and $K_j$ is the
chosen penalty. Take
\[
                 U_j=A(B_j),\qquad u_j=2|V(B_j)|-b_j.
\]
Lemma~\ref{lem:layers} gives the other equality. All finite
assignments used in the binary case can be rational, and the
upper bound holds on real assignments. Thus the values agree on
all three fields. Each $\sigma_j$ lies in $[0,1/c]$, since the
first time is positive. The tail after global index $s$ is at
most $c^{-s-1}$, since $t_i\ge i$.

\subsection{Forcing long gaps in actual time}\label{sec:gaps}

A computable simulation can take arbitrarily long between outputs.
Prescribing a rapidly increasing numerical lower bound for $t_i$
alone does not prove \eqref{eq:lacunary}. Instead we make the
duration of the preceding interval available in a counter.

It is convenient to allow a transition to change each of a fixed
finite number of counters by one, zero or minus one, while testing
at most one for zero. This is precisely the form of the polynomial
update in Section~\ref{sec:system}, which applies the pair rule
to each counter separately. Decrements will occur only on positive
counters. The additional operation in the following construction
is an unconditional increment in parallel with an ordinary
instruction. It does not increase the expression size per update
beyond a fixed constant. We count each such transition once.

Start with a nonempty initialization interval and use two extra
counters alternately. During the first interval increment the
first counter at every step up to and including the reward
transition. The other counter is zero. At that transition change
the control bit that selects which counter is active. During
the next interval increment the second counter at every step,
while the first contains the length of the previous interval.
For each unit removed from the previous counter, execute at least
$i+1$ steps before removing the next unit or leaving the delay,
where $i$ is the index of the preceding reward. This loop can
use a separate counter for $i+1$ and a scratch counter, moving
its units to the scratch counter and back. At the end the previous
counter is zero and can be used for the next interval's duration.
All graph computations and the required penalty delays take
place with the active duration counter still running.

In detail, put $s_i=t_i+1$ for the number of transitions through
the $i$th reward, $s_0=0$ and $d_i=s_i-s_{i-1}$. This arrangement
ensures
\[
                d_{i+1}\ge(i+1)d_i,\qquad s_i\le2d_i .
\]
The latter follows by geometric summation, since successive
durations at least double. Hence
$t_{i+1}/(t_i+1)\ge (i+1)/2-1/s_i$, proving
\eqref{eq:lacunary}. The computation still reaches every reward,
because each extra delay uses only finite counter values. This
argument controls the times before the choice of $c$ and requires
no program to predict its own future runtime.

We have proved all the identities of Theorem~\ref{thm:series}.
To obtain the full statement, in particular an algorithm producing
the adjacency matrices and integer constants, we now justify the
effective selection of the finite penalty.

\section{An effective bound for the penalty}\label{sec:effect}

A degree assertion about one graph can use fixed integers whose
existence has been proved. A many-one reduction to a problem on
finite graphs requires an algorithm producing the actual integers.
We give one here. The bounds are deliberately coarse. They also
show that the only unbounded search in the conversion of polynomial
relations to a graph is a search for a finite algebraic derivation,
whose existence follows from explicit identities.

\subsection{Choosing the geometric base}

For a polynomial expression count every variable or constant as
one node and every operation as one node. Expand products and
powers only into expression trees, without distributing products
over sums. Treat a coordinate of the tuple as a variable. Thus
the expression for a fixed operator represented by a product of
two signs has size one when used as a tuple coordinate. It is
expanded into signs only when forming the actual equations.
Let $b\ge2$ be an integer at least every size in the
following finite list.
\begin{itemize}
\item all coordinate expressions for $f$,
\item the reports $M$ and $q_{\mathcal R}$ for all outputs,
\item the number of branches in the whole fixed transition rule.
\end{itemize}
If a branch test occurs several times in one coordinate, count
its occurrences separately in the first item. Such a $b$ is
read directly from the program. Use
\[
                        b_0=8b,\qquad c=2b_0 .
\]
We verify that these choices suffice, including for the variant
with the two duration counters.

The estimate of Lemma~\ref{lem:counter} holds with $C_1=2$.
At zero the rank error is at most $\eta$, since
$(AB+BA)AB=ABAB+I$. At positive odd $n$ the bound
$2(n+1)^2\eta$ follows by induction in increments of two.
The doubling estimate preserves it since
\[
          2(n+1)^2+4(n+1)\le2(2n+1)^2\qquad(n\ge1).
\]
At an intended configuration replace each evaluated zero test
in the transition by the exact scalar for that branch. There are
at most $b$ occurrences per coordinate, each at cost at most
$2(t+1)^2\eta$. On exact branch indicators the output is the
intended next tuple, including the extra unconditional increment.
Thus, writing $e_t$ for the maximum error of an entry of
$f^t(\bxz)$ from $\bxi$, we have
\[
               e_0=0,\qquad e_{t+1}\le b e_t+2b(t+1)^2\eta .
\]
For $t\ge0$, $(t+1)^2\le4^t$. Induction gives
$e_t\le b_0^t\eta$. Therefore for either report $q$,
\begin{equation}\label{eq:explicitgrowth}
 \operatorname{size}(q\circ f^t)\le b b_0^t,\qquad
 d(q(f^t(\bxz))-q(\bxi))\le b b_0^t\eta .
\end{equation}
The size bound follows by replacing each tuple leaf by at most
$b$ nodes at each substitution. For the binary test reports
$q(\bxi)$ involves at most $b$ word occurrences, each a product
of at most $t$ letters, with identity used at initialization.
Once the intended state is fixed, it has an expression in the
four address signs of size at most $4b(t+1)$, with zero and
identity constants allowed.

\subsection{A dimension-free error ledger}

We next make the constants of Lemma~\ref{lem:copy} explicit. For
a block matrix the rank is at most the sum of its block ranks,
by embedding each block separately in the full rectangle. For
distinct indices $j,k$, the distance of $U_j^*U_k$ from
$U_j^*Q_j Q_k U_k$ is at most $2\eta$, since $U_jT=U_j$ exactly.
The latter product has rank at most $\eta$. In the notation of
that lemma this gives
\[
       d(U^*U-\widehat T)\le3c^2\eta,\qquad
       d(UU^*-I)\le(c+1)\eta .
\]
For any $H$ put $H'=\diag(THT,\ldots,THT)$. Then
\[
 \begin{aligned}
 d(U^*\Phi(H)U-H')
 &=d\big((U^*U)H'(U^*U)-\widehat T H'\widehat T\big)\\
 &\le6c^2\eta .
 \end{aligned}
\]
The first equality uses support on $\widehat T$. Rank cannot
increase on multiplication, so
\begin{equation}\label{eq:explicitcopy}
      0\le c\,d(THT)-d(\Phi(H))\le6c^2\eta,\qquad
      |d(P)-(1-1/c)D|\le 8c\eta .
\end{equation}
The dimension estimate follows by taking $H=I$ and dividing
the error by $c$.

For an expression $q$ of size $\ell$, removing off-diagonal
blocks from its entries costs at most $2\ell\eta$.
Each omitted block is a compression of a commutator with $P$
up to sign. The same cost is valid for the initial tuple.
Its $P$-blocks differ from the corresponding current $P$-blocks
by at most $\eta$ per entry. Therefore
\begin{align}
 d\big(Pq(\bx)P-Pq(\bxz)P\big)&\le5\ell\eta,\label{eq:pexplicit}\\
 \left|d(q(\bx))-d(Pq(\bx)P)-d(Tq(\bx)T)\right|
                                  &\le 2\ell\eta.\label{eq:sexplicit}
\end{align}
In the second inequality the two omitted off-diagonal blocks of
the output have rank at most $\ell\eta$ each. Indeed, expand its
commutator with $P$ by the product rule and use the entrywise
commutator bounds. This avoids a second replacement of the input
entries.

For the image under $\Phi$, replacing the input entries by block
diagonals costs at most $2c\ell\eta$. Each multiplication node now
uses $U^*U$ once and hence contributes at most $3c^2\eta$.
Each constant needs at most $(c+1)\eta$, and each variable needs
at most $(2c+1)\eta$ to replace its block diagonal image by the
corresponding update coordinate. Summing these estimates gives
\begin{equation}\label{eq:hexplicit}
                d\big(\Phi(q(\bx))-q(f(\bx))\big)
                                  \le 10c^2\ell\eta .
\end{equation}
These estimates allow arbitrary sizes of the matrix entries.
For example multiplying a nearly zero residual by a large scalar
can destroy a norm bound but cannot increase its rank.

\subsection{Combining the constants}

For an address sign $S$, the square defect of $PSP$ on the root
is $-PSTSP$ there. Its rank is at most $\eta$ by the
commutator bound. The repaired restriction thus differs from
the compression by rank at most $\eta$. First removing
the off-diagonal blocks of each occurrence and then making this
repair costs at most $3\eta$ per letter. For the word expression
after \eqref{eq:explicitgrowth} this is at most
$12b(t+1)\eta$. Denote by $m_t$ the ideal report rank on the
root, either $d(M_t^P)$ or $\rho_t d(P)$ according to the
report. For $r_t=d((q\circ f^t)(\bx))$, equations
\eqref{eq:explicitgrowth} and \eqref{eq:pexplicit} bound the
root rank error by
\[
                   (5b b_0^t+b b_0^t+12b(t+1))\eta
                      \le18b b_0^t\eta .
\]
The error for the tail rank from $r_{t+1}/c$ is at most
$(6c^2+10c^2 b b_0^t)\eta/c$ by
\eqref{eq:explicitcopy} and \eqref{eq:hexplicit}.
Including \eqref{eq:sexplicit} gives the uniform bound
\[
            |r_t-m_t-r_{t+1}/c|
                          \le 100 c^2 b b_0^t\eta .
\]
Since $b_0/c=1/2$, the error in the summed recurrence is at most
$200 c^2 b\eta$. Replacing $d(P)$ by $(1-1/c)D$ in a weighted
sum with coefficients bounded by $c^{-t}$ adds at most
$8c^2\eta/(c-1)$. The readout equation or calibration equation
uses at most one further $\eta$ each. In particular in
\eqref{eq:calibrated} the explicit bound
\begin{equation}\label{eq:Cstar}
              d(E)+d(F)\le D(1+\sigma_j)+C_*\eta,
                    \qquad C_*=1000 c^2 b
\end{equation}
is valid for the chosen output. There is no dependence on $j$
if the maximum defining $b$ is taken over all the outputs.

\subsection{Computing the finite conflict graph}

It remains to choose the constant $C_0$ in
Section~\ref{sec:penalty} effectively. Merely knowing that an
abstract inequality holds on all matrices of every size would not
supply such a procedure. We use instead the membership of specific
polynomials in a finitely generated ideal.

Write the generators of the free algebra as $X_1,\ldots,X_l$, one
for each part. Form a finite list $g_1,\ldots,g_a$ of defining
polynomials. These are $X_i^2-X_i$, the two products for each
conflicting pair including within partitions, and the partition
sums minus $1$. In each original polynomial substitute $2X_i-1$
for the sign with positive part $X_i$. For each resulting
polynomial $p$ search for a finite identity
\begin{equation}\label{eq:ideal}
                      p=\sum_{\nu=1}^{N_p} a_\nu w_\nu
                                   g_{i_\nu} v_\nu
\end{equation}
with $a_\nu\in\Z[1/2]$ and words $w_\nu,v_\nu$, possibly empty.
An enumeration can bound the term count, word lengths, absolute
numerators and exponents of two in the denominators by a common
increasing integer. At every bound there are only finitely many
lists and equality is tested by collecting coefficients of words.

For termination note that the identities in Section~\ref{sec:encode}
recover $p=0$ in the quotient by precisely these generators.
Where a constraint is used on both sides of a product we have
included both orders among the defining polynomials. In particular
one need not search for an implication from one polynomial to its
adjoint by positivity. Conjugating a sign is a polynomial expression
and taking the inverse of a word reverses letters, using only
the sign-square identities. Thus the required finite decompositions
exist in the associative algebra. Expanding any polynomial
multipliers into words gives \eqref{eq:ideal}.
When evaluated in a partial packing, every summand there has rank
at most the total missing dimension $\Delta$, as used earlier.

Take $C_0=\max(1,\max_p N_p)$ and $K=C_0C_*+1$. The integers
$b_j$ and $u_j$, the twin multiplicities and all adjacency lists
are now effective. The algorithm does not determine existence of
perfect strategies by a matrix search. That existence was used
only to prove that the chosen graph attains the required limiting
value. This completes the proof of Theorem~\ref{thm:series}.

\begin{remark}
This is a search under a proved membership guarantee. In particular
we require no decision procedure for nonmembership in an ideal.
The term counts can be far larger than those in an optimized
algebraic conversion. Their role is to give an effective graph
on every input.
\end{remark}

\section{Independent degrees on a graph of diameter two}\label{sec:pair}

We first determine the degree of each $\sigma_j$, then separate
the two graph parameters by a substitution into a five-cycle.
The argument will also account for robustness under vertex deletion.

\subsection{One-sided approximation and degrees}

We use elementary recursion theory with any fixed effective coding
of finite strings, machines and rational numbers by natural numbers
\cite{Rogers,Soare}. A lower semicomputable real is the limit of a
computable nondecreasing sequence of rationals. Equivalently its
open lower cut, consisting of the rationals strictly below it,
is c.e. For this equivalence enumerate the strict inequalities
witnessed by individual terms of the sequence. In the other
direction take successive maxima of enumerated rationals, starting
with a known lower bound or waiting for the first one. The dual
description holds with upper cuts.

\begin{lemma}\label{lem:cut}
A one-sided semicomputable real has c.e.\ Turing degree.
\end{lemma}
\begin{proof}
For a rational real the assertion is immediate. For an irrational
real a precision oracle decides comparison with any rational by
successive refinements, since equality cannot occur. Hence it
computes the relevant open cut. Conversely either cut permits
approximation by bisection, first locating an interval with
integer endpoints if needed. The relevant cut is c.e.
\end{proof}

The rational case distinction in this proof is for a fixed number.
There is no need to decide uniformly whether a given one-sided
name has a rational limit.

\begin{lemma}[Reading finitely many bits]\label{lem:decode}
For each $j$, the real $\sigma_j$ of \eqref{eq:targetseries}
has the Turing degree of $A_j$. There is a computable precision
bound for deciding any prescribed finite initial segment of
$A_j$ from a single approximation to $\sigma_j$.
\end{lemma}
\begin{proof}
Membership queries give arbitrary precision by truncation of
the sum with its geometric tail. Conversely compare two possible
sequences of bits at their first differing global position $i$.
Allow all later positions to be used, even those of other types.
The weight difference at $i$ exceeds the maximal later sum
by at least
\begin{equation}\label{eq:separation}
       \omega_i-\sum_{t>t_i}(1-1/c)c^{-t}
                 =(c-2)c^{-(t_i+1)}>0.
\end{equation}
Fix $N$ and put $i_*=r(N-1)+j$. For each binary string of length
$N$ form the rational sum of the indicated terms for this type
up through $i_*$. Attach to that sum the closed interval extending
to its right by $c^{-(t_{i_*}+1)}$. The true value belongs to the
interval of its prefix. By \eqref{eq:separation} the intervals of
different strings are separated by at least
$(c-2)c^{-(t_{i_*}+1)}$. Indeed all later chosen positions and the
whole tail interval together fit within the sum over times after
the first difference.
An approximation with error less than one third of this separation
picks out the unique prefix whose interval lies within the error
allowance. The required precision is computable from $N$ and the
clock without any bound on when an input enters its enumerated set.
\end{proof}

For the upper bound on the possible degrees in
Theorem~\ref{thm:classification}, apply Lemma~\ref{lem:cut} to
the one-sided approximations in Section~\ref{sec:gap}.
For the lower bound we can already realize either coordinate
alone by Theorem~\ref{thm:series}. Simply taking a disjoint union
of those examples could leave the unwanted packing value of the
rank example as an extra summand. A join can have the corresponding
problem for rank. We first isolate the required information on two
different sides of a join.

\subsection{Making unwanted parameters irrelevant}

For a graph $X$ intended to carry a rank and a graph $B$ intended
to carry a packing number, choose positive integers $a,M$ with
\[
                       a>|V(X)|,\qquad M\ge |V(B)| .
\]
Set $Y=B\sqcup I_a\sqcup K_M$, where $K_M$ is the complete graph.
Every packing of a clique has value at most one and this value is
realized by one full space. Its projective rank is $M$ by
orthogonality. For the edgeless graph the corresponding values
are $a$ and $1$. Lemma~\ref{lem:join} therefore gives
\begin{equation}\label{eq:y}
                \xiK(Y)=M,\qquad \pK(Y)=a+1+\pK(B).
\end{equation}
Here $\xiK(B)\le |V(B)|$ follows by choosing different coordinate
lines. Since $\pK(X)\le|V(X)|$, a second application yields
\[
             \xiK(X\vee Y)=\xiK(X)+M,\qquad
             \pK(X\vee Y)=a+1+\pK(B).
\]
The sum and maximum act on opposite coordinates. The clique
contributes a constant packing value, while its large rank
replaces the entire unknown rank of $B$.

The join has diameter two as soon as one side contains nonadjacent
vertices. Its complement is disconnected. We next modify this
operation so that the complement also has diameter two. The
additional vertices will change the packing value by a known
integer and leave the rank unchanged.

\subsection{Substitution into a five-cycle}

For graphs $X,Y$ and an integer $s\ge1$ put
\[
                    W=C_5[X,Y,I_s,I_s,I_s].
\]
This notation means that the five vertices in cyclic order are
replaced by the indicated nonempty graphs. Two distinct groups
are completely joined on an edge of the cycle and have no edges
between them otherwise. Denote the last three groups by
$A_0,A_1,A_2$, in that order. The only edges between groups are
\[
               XY,\quad YA_0,\quad A_0A_1,\quad A_1A_2,\quad A_2X .
\]
All internal edges of $X$ and $Y$ are retained.

\begin{lemma}\label{lem:C5}
Suppose $Y=B\sqcup I_a\sqcup K_M$ with
\[
             M\ge\max(2,|V(B)|),\qquad a\ge|V(X)|+s .
\]
Then
\begin{equation}\label{eq:C5}
                  \xiK(W)=M+\xiK(X),\qquad
                  \pK(W)=a+1+s+\pK(B).
\end{equation}
If $|V(X)|\ge s$ then $W$ has property $\mathcal D_{s-1}$.
\end{lemma}
\begin{proof}
The induced join $X\vee Y$ gives the rank lower bound. To see the
reverse direction take an equal-rank representation of $X$ of
rank $r$ in dimension $D$. Use a separate $Mr$-space for $Y$.
Decompose it as the sum of $M$ coordinate $r$-spaces. Assign
these spaces to the clique and assign distinct ones to vertices
of $B$, reusing them across the two components. Use any one for
the isolates. Denote the first two coordinate spaces by $V_1,V_2$.
In the $D$-space choose any coordinate $r$-space $V_0$.
Assign every member of $A_i$ the space $V_i$, $0\le i\le2$.
Indeed $A_0$ conflicts with all of $Y$ and with $A_1$, $A_2$
conflicts with all of $X$ and with $A_1$, and $V_1,V_2$ are
orthogonal. All required zero products hold in dimension $D+Mr$.
Taking infima gives the rank identity.

For packing, in ambient dimension $d$ let $t$ be the dimension of
the span of all the spaces at vertices of $Y$. The sum of ranks
on $Y$ is at most $t\pK(Y)$. The spaces of $X$ and $A_0$ lie in
its orthogonal complement. Without imposing any additional
constraint between these two groups, their total rank is at most
\[
                         (d-t)(\pK(X)+s).
\]
These inequalities remain true for the zero span and use
Lemma~\ref{lem:four} for rational restrictions. Pair the vertices
of $A_1$ and $A_2$ by a bijection. Each pair is an edge and its
two ranks sum to at most $d$, so the remaining total is at most
$sd$. By the assumption on $a$ we have
$\pK(Y)\ge\pK(X)+s$. Dividing by $d$, the upper bound becomes
\[
        \frac td\pK(Y)
          +\left(1-\frac td\right)(\pK(X)+s)+s
                                \le \pK(Y)+s .
\]
Conversely use an arbitrary packing of $Y$, put the whole space
on each vertex of $A_2$ and use zero elsewhere. Those whole
spaces have no edge to $Y$. Taking suprema and using
\eqref{eq:y} proves the second identity.

For the last assertion, each group has at least $s$ vertices.
Deleting at most $s-1$ leaves all groups nonempty. In the graph
and in its complement the graph between groups is a five-cycle,
since the complement of a five-cycle is a five-cycle. Any two
vertices in one group have a common neighbor in another group.
Vertices in distinct groups are adjacent or have a common
neighbor by the same property of the cycle. In both cases
nonadjacent groups remain, so both diameters are exactly two.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
Given two c.e.\ sets $A_1,A_2$ and $k$, use
Theorem~\ref{thm:series} with $r=2$. Put $s=k+1$ and
$X=U_1\vee K_s$ to ensure $|V(X)|\ge s$ without disturbing
the degree. Use $B=B_2$ in Lemma~\ref{lem:C5}, with
$a=|V(X)|+s$ and $M=\max(2,|V(B)|)$. The resulting graph
has the required property, and \eqref{eq:C5} gives
\begin{equation}\label{eq:independent}
             \xiK(W)=(M+s+u_1)-\sigma_1,\qquad
             \pK(W)=(a+1+s+b_2)+\sigma_2 .
\end{equation}
Everything outside the signed series terms is an effective integer.
Both values agree over all three fields. Apply
Lemma~\ref{lem:decode} to get the two prescribed degrees.
The necessity was proved above by Lemma~\ref{lem:cut}.
\end{proof}

\subsection{Varying the offsets without changing the degree}

The two added constants in \eqref{eq:independent} can be increased
independently by any nonnegative integers. Increasing $M$ enlarges
the clique, keeps its packing value at one and leaves the condition
on $a$ unchanged. Increasing $a$ adds isolates inside $Y$ without
changing the maximum rank $M$. Thus for fixed input sets and
clock, every sufficiently large pair of integer offsets is available.
In particular, if a finite list of constructions is compared one
can equalize all the rank offsets and separately all the packing
offsets by taking their maxima and enlarging the corresponding
groups. This does not require deciding any relation among the input
sets.

A simple application is to produce a graph with a constant sum
of the two parameters. Use $U_1$ and $B_1$ from one and the same
series, in place of $U_1$ and $B_2$. The formulas then read
\[
                        \xiK(W)=m-\sigma_1,\qquad
                        \pK(W)=l+\sigma_1
\]
for integers $m,l$. When $A_1$ is complete c.e., both numbers
compute halting while their sum is the known integer $m+l$.
This illustrates why the positivity of the summands in the oracle
argument for \eqref{eq:packing} must be accompanied by the same
direction of semicomputability. Here cancellation occurs between
a decreasing and an increasing approximation.

\section{Arithmetic of a common schedule}\label{sec:arith}

The same construction controls arithmetic information independent
of the Turing degree. We first isolate a lemma about real series.
It uses only separation of successive denominators and the fact
that the coordinates change one at a time.

\subsection{Rational truncations}

Fix $c\ge3$ and positive increasing times $t_i$ satisfying
\eqref{eq:lacunary}. Write
\[
        Q_i=c^{t_i+1},\qquad \omega_i=\frac{c-1}{Q_i}.
\]
Let $D_1,\ldots,D_d$ be disjoint infinite sets of positive
integers, with no effectivity assumption for now. Set
\[
      x_j=\sum_{i\in D_j}\omega_i,\qquad
      x_j^{(s)}=\sum_{i\in D_j,\,i\le s}\omega_i,
      \qquad
      x=(x_1,\ldots,x_d),\quad x^{(s)}=(x_1^{(s)},\ldots,x_d^{(s)}).
\]
The denominators $Q_i$ form a divisibility chain. In particular
$Q_s x^{(s)}$ has integer coordinates even if the $s$th term
was unused. We have
\begin{equation}\label{eq:smalltail}
       0<x_j-x_j^{(s)}
                \le\sum_{t\ge t_{s+1}}(1-1/c)c^{-t}
                = c^{-t_{s+1}} .
\end{equation}
For each fixed $a>0$ the right hand side times $Q_s^a$ tends
to zero. The use of the same denominator across all coordinates
is crucial for testing polynomials of several variables.

\begin{lemma}\label{lem:liouville}
Each $x_j$ is a Liouville number. For every polynomial
$P\in\Q[X_1,\ldots,X_d]$ such that $P(x)=0$, the equality
$P(x^{(s)})=0$ holds for all sufficiently large $s$.
\end{lemma}
\begin{proof}
If $x_j$ were a rational of denominator $b$, the nonzero difference
in \eqref{eq:smalltail} would be at least $1/(bQ_s)$. This
contradicts the tail estimate. The rational approximants have
unbounded reduced denominators because they converge to an
irrational number. For any positive integer $a$, for all large
$s$ the error is less than $Q_s^{-a}$ and therefore less than the
inverse $a$th power of the reduced denominator. This proves the
Liouville assertion.

After clearing denominators suppose that $P$ has integer
coefficients and total degree $l$. A nonzero $P(x^{(s)})$ has
absolute value at least $Q_s^{-l}$. On $[0,1]^d$ the sum of the
absolute values of the first partial derivatives of $P$ is bounded
by a finite constant $C_P$, for example the sum of the absolute
coefficients weighted by the corresponding total degrees.
Thus when $P(x)=0$,
\[
            |P(x^{(s)})|\le C_P\|x-x^{(s)}\|_\infty
                        \le C_P c^{-t_{s+1}} .
\]
For all sufficiently large $s$ this is smaller than $Q_s^{-l}$.
Hence $P(x^{(s)})=0$ as claimed.
\end{proof}

\begin{proposition}\label{prop:independence}
The numbers $x_1,\ldots,x_d$ are algebraically independent.
\end{proposition}
\begin{proof}
Suppose a nonzero rational polynomial $P$ of least total degree
vanishes at $x$. It is nonconstant. Choose a variable $X_j$
which occurs in it. Its derivative $P_j=\partial P/\partial X_j$
is a nonzero polynomial of strictly lower degree.

For every sufficiently large $s\in D_j$ the points $x^{(s-1)}$
and $x^{(s)}$ both annihilate $P$ by Lemma~\ref{lem:liouville}.
They differ exactly by $\omega_s e_j$, because the sets are
disjoint. Thus
\[
          0=\frac{P(x^{(s-1)}+\omega_s e_j)-P(x^{(s-1)})}{\omega_s}
            =\int_0^1 P_j(x^{(s-1)}+u\omega_s e_j)\,du .
\]
As $s\to\infty$ through $D_j$ the arguments in the integral
converge uniformly to $x$. Continuity yields $P_j(x)=0$.
This contradicts the minimal degree of $P$.
\end{proof}

For two variables the proof can be read as a test for any
proposed plane curve. If it contained the limiting point,
the small denominators would force it through every sufficiently
late truncation. Infinitely many horizontal steps and infinitely
many vertical steps would then force both partial derivatives
to vanish at the limit. Working with a relation of minimal degree
excludes even the case of a singular limiting point.

\subsection{Use of prescribed degrees}

\begin{proof}[Proof of Theorem~\ref{thm:arithmetic}]
For $p$ prescribed pairs, choose $2p$ c.e.\ sets $S_j$ representing
the degrees in order. Replace each by
\[
                      A_j=\{2n:n\ge1\}
                       \cup\{2n-1:n\in S_j\}.
\]
Every $A_j$ is infinite and has precisely the degree of $S_j$.
Apply Theorem~\ref{thm:series} to the entire list with $r=2p$,
including the extra delays of Section~\ref{sec:gaps}.
The global index sets
\[
                   D_j=\{r(n-1)+j:n\in A_j\}
\]
are disjoint and infinite. Hence the $\sigma_j$ in
\eqref{eq:targetseries} satisfy the two preceding arithmetic
results. For pair $l$ use $U_{2l-1}$ and $B_{2l}$ in the
construction of \eqref{eq:independent}, with $s=k+1$ as before.
The resulting tuple of graph values is obtained from the
$\sigma_j$ by independent coordinate transformations
$X_j\mapsto M_j\pm X_j$ with $M_j$ integers. These transformations
induce an invertible substitution on the polynomial ring over
$\Q$, preserve reduced denominators of rational approximants,
and preserve every Turing degree. Thus all the required
properties hold together.
\end{proof}

\begin{corollary}
For any fixed c.e.\ degree, the field generated over $\Q$ by the
projective ranks of that degree has infinite transcendence degree.
The same is true for projective packing numbers. It suffices in
both statements to use graphs with $\mathcal D_k$ on which rational,
real and complex values agree.
\end{corollary}
\begin{proof}
For each positive integer $p$ use the theorem with $p$ identical
pairs of that degree. The resulting $p$ ranks alone are
algebraically independent, and likewise for the $p$ packing
numbers. The transcendence degree of either field is therefore
at least $p$ for every $p$.
\end{proof}

This type of conclusion is compatible with the earlier constructions
of algebraic independence in \cite{GanzTrans,GanzAlgebra}. The
point here is the combination with a prescribed computational
degree and the simultaneous choice of a second parameter. The
argument does not import a transcendence result about a special
function.

\subsection{A criterion for rationality within the construction}

\begin{proposition}\label{prop:finite}
In Theorem~\ref{thm:series} with \eqref{eq:lacunary}, for a fixed
$j$ the following conditions are equivalent.
\begin{enumerate}
\item $A_j$ is finite.
\item $\pK(B_j)$ is rational.
\item $\xiK(U_j)$ is algebraic.
\end{enumerate}
If the set is infinite both values are Liouville numbers.
The same assertions apply separately to the two coordinates
of \eqref{eq:independent}, using their respective input sets.
\end{proposition}
\begin{proof}
For a finite set its series is rational. For an infinite set
apply Lemma~\ref{lem:liouville} and
Proposition~\ref{prop:independence} to the single infinite
index set $D_j$. These show directly that $\sigma_j$ is
Liouville and transcendental. The integer shifts and sign changes
do not alter either property.
\end{proof}

We can arrange a stronger contrast between different representations
of one degree. If a degree is noncomputable, its c.e.\ representatives
are necessarily infinite, so the calibrated series above always
gives transcendental values. For the computable degree one can
use a finite set and obtain rational values, or the entire positive
integers and obtain computable Liouville values. The graph alone
does not carry a record of which enumeration was used to construct
it. The next section analyzes what can be determined from its
finite adjacency matrix.

\section{The complexity of recognizing computable optima}\label{sec:index}

An adjacency matrix is finite. On such an input, asking whether
the optimum is a computable real permits an approximation algorithm
that depends on the individual graph. We now analyze the complexity
of that property as a set of finite strings. We include the
recursion-theoretic reductions to specify exactly where uniform
effectivity of the graph construction is used.

\subsection{Upper bounds from one-sided sequences}

Use a conventional computable coding of square zero-one matrices
and reject any input that is not the adjacency matrix of a
nonempty finite simple graph. This preliminary test is decidable.
The property $\mathcal D_k$ is also decidable by finitely many
vertex deletions and shortest-path computations.

For either parameter write $x_G=\pK(G)$ or $x_G=-\xiK(G)$ so
that the number is lower semicomputable uniformly in the graph.
Let $a_{G,s}$ be nondecreasing computable rational approximants.
For example over the rationals search all projection entries of
bounded height and dimension and keep the best objective seen,
using trivial feasible values to start. Over the reals or complex
numbers test all dimension and rank lists up to a bound, with
quantifier elimination. The minus sign for projective rank makes
all approximations increase.

\begin{lemma}\label{lem:sigma3}
The set of $G$ for which $x_G$ is computable belongs to
$\Sigma^0_3$.
\end{lemma}
\begin{proof}
Use an effective list of all programs printing rational numbers.
For program $e$, write $b_{e,G,s}$ for the minimum of the trivial
upper bound $|V(G)|+1$ and all rational outputs produced through
stage $s$. Disregard malformed outputs. This convention makes
the approximants total computable functions even for a program
that never prints anything. They are nonincreasing.
For a fixed $G$ the required predicate is
\begin{equation}\label{eq:index}
 \exists e\quad
 \left[
  \big(\forall s\quad a_{G,s}\le b_{e,G,s}\big)
  \quad\land\quad
  \big(\forall m\ \exists s\quad b_{e,G,s}-a_{G,s}<2^{-m}\big)
 \right].
\end{equation}
Indeed, by monotonicity the first clause bounds the lower sequence
by the upper one even at different stages. For any stages $r,s$
use the inequalities at $\max(r,s)$. The second clause makes their
limits coincide and provides a terminating search for a bracket
at each precision. Conversely a procedure computing $x_G$ for this
one input can print upper rational estimates converging to the
value. Its code can have the finite graph built in. It therefore
witnesses \eqref{eq:index}. Pairing the universally quantified
indices puts the predicate into $\Sigma^0_3$ form.
\end{proof}

For simultaneous computability use a pair of programs in the
outer existential quantifier. The same upper bound holds.
The argument does not convert a successful decision of the
predicate into an algorithm uniformly finding a witness program.

\subsection{A direct many-one reduction}

We use the following standard form of the completeness argument
for indices of computable c.e.\ sets, in the notation of
\cite{Rogers,Soare}. A proof is given because we will also use
the stronger behavior of the constructed sets in the two cases.
Write $K_0$ for a fixed complete c.e.\ halting set.

\begin{lemma}\label{lem:markers}
Let $R$ be a decidable relation on four nonnegative integers.
There is a uniform enumeration of c.e.\ sets $D_e$ satisfying
\[
\begin{array}{ll}
 D_e\text{ is cofinite}
     &\text{if }\exists i\ \forall j\ \exists t\ R(e,i,j,t),\\
 K_0\le_T D_e
     &\text{otherwise}.
\end{array}
\]
\end{lemma}
\begin{proof}
Use stages $s=0,1,\ldots$ and for $i\le s$ define the
nondecreasing length of agreement
\[
        l_i(s)=\max\{l\le s\mid \forall j<l\
                          \exists t\le s\ R(e,i,j,t)\}.
\]
Before index $i$ is considered, including at stage $-1$, set its length to zero. The sequence
$l_i(s)$ is unbounded exactly when $\forall j\,\exists t\,
R(e,i,j,t)$. Say that $i$ acts at stage $s$ if its length has
strictly increased.

Maintain a finite partial list of markers $m_j$, each occupying
a distinct nonnegative integer. Whenever a marker is removed,
enumerate its old position into $D_e$. A new position is chosen
larger than the current stage and every number previously used
as a position or enumerated. The following operations at stage
$s$ are finite.
\begin{enumerate}
\item Remove every live marker $m_j$ with $j$ already listed in
$K_0$ by stage $s$. Also remove each $m_j$ for which some
$i\le j$ acts at this stage.
\item Assign a new position to each currently missing $m_j$ with
$j\le s$ not yet listed in $K_0$.
\item Enumerate into $D_e$ every number at most $s$ which is not
a live marker position.
\end{enumerate}
If some $i$ acts infinitely often, every marker with index at
least $i$ is eventually removed from each position it occupies.
A number never enumerated into $D_e$ must from its own stage
onwards be a continuously occupied position. Removal would
enumerate it and all new positions are fresh. Only indices below
$i$ can permanently occupy such positions. Thus $D_e$ is cofinite.

If every $i$ acts only finitely often, each $j\notin K_0$
eventually has a permanent marker, since only finitely many
$i\le j$ can cause its removal. Every position occupied by a
marker with $j\in K_0$ is eventually enumerated. With oracle
$D_e$ decide membership of $j$ in $K_0$ by simulating stages.
Return yes if $j$ enters $K_0$, and return no if a current
position of $m_j$ does not belong to $D_e$ according to the
oracle. A position outside $D_e$ can never be removed, so the
negative answer is sound. The two alternatives ensure termination.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:index}]
Take any $\Sigma^0_3$ set given by a decidable $R$ as in
Lemma~\ref{lem:markers}. From $e$ compute the program enumerating
$D_e$, shifting indices by one for positive indexing.
Use this set for both inputs of the effective construction in
Theorem~\ref{thm:classification}. The program producing the graph
is total by Section~\ref{sec:effect}. In the positive case both
degrees are $\mathbf{0}$ because every cofinite set is computable.
No list of its exceptional elements is needed to construct the
graph. In the negative case both degrees are $\hop$.
This is a computable many-one reduction for either coordinate,
and for simultaneous computability. It works for any of the
three fields and for $\mathcal D_k$ at each fixed $k$. The upper
bound follows from Lemma~\ref{lem:sigma3}.
\end{proof}

By using a fixed computable input in one coordinate of the
construction, the hardness assertion for the other coordinate
holds even if the first one is forced to be an integer. More
precisely take the empty set, whose series is zero. This is a
promise about a value of the graph produced by the reduction.
Testing that promise on an arbitrary graph is a different problem.

\subsection{Arithmetic recognition}

The graph tests for rationality and algebraicity also have a
direct lower bound. We give it separately from the completeness
statement above to avoid assuming that computability and
rationality coincide on the constructed examples.

\begin{proposition}\label{prop:arithhard}
For either parameter on finite graphs, recognition of a rational
value and recognition of an algebraic value are each
$\Sigma^0_2$-hard and belong to $\Sigma^0_3$. The same bounds hold
for simultaneous rationality and for simultaneous algebraicity
of both parameters. The hardness holds with $\mathcal D_k$ for
any fixed $k$, and with the same values over all three fields.
\end{proposition}
\begin{proof}
For a predicate $\exists i\,\forall j\,R(e,i,j)$, with $R$
decidable, enumerate at stage $s$ the least $i\le s$ satisfying
$R(e,i,j)$ for all $j\le s$, or $s+1$ if no such $i$ exists.
If a witness exists the sequence is eventually constant at the
least witness. Indeed each smaller candidate is permanently
excluded by a fixed counterexample, and the witness itself
survives. If no witness exists the sequence eventually exceeds
each fixed bound. The set of enumerated numbers is therefore
finite in the first case and infinite in the second. Shift to
positive indices and use this set in both coordinates of the
lacunary construction. Proposition~\ref{prop:finite} gives the
claimed lower bounds.

For the upper bounds use $x_G$ and $a_{G,s}$ as above. Rational
numbers have a computable enumeration. Real algebraic numbers
also have one with uniform rational approximations, for example
by enumerating nonzero integer polynomials and rational intervals
isolating a single real root, using real algebraic decision.
For one candidate value take a computable nonincreasing sequence
of upper rational bounds $b_s$ converging to it. Then
$\lim_s a_{G,s}=\lim_s b_s$ exactly when the two clauses in
\eqref{eq:index} hold with this $b_s$. Negating a candidate
when necessary preserves both classes of numbers.
Existence of a candidate or candidate pair gives the stated
upper bound.
\end{proof}

\subsection{Fixed rational comparisons}

For a lower semicomputable value $x_G$ the strict test $x_G>q$
is c.e.\ on pairs $(G,q)$. Equality has a different description.
It requires that the increasing approximations never exceed $q$
and eventually exceed $q-2^{-m}$ for each $m$. Thus it is
$\Pi^0_2$ uniformly in the graph and the rational threshold.
The following special comparison in the calibrated family
illustrates the effect of the integer offsets.

\begin{proposition}\label{prop:cutcomplete}
On input a finite graph $G$ and an integer $b$, the test
$\pK(G)>b$ is c.e.-complete. On input $G$ and an integer $u$,
the test $\xiK(G)<u$ is c.e.-complete. Both statements hold
for graphs in $\mathcal D_k$ and the same three fields.
\end{proposition}
\begin{proof}
The upper bounds are the strict comparisons just described.
Given a machine, use the set that enumerates just $1$ if the
machine halts and stays empty otherwise. The two coordinates of
\eqref{eq:independent} with that input are the effective integers
displayed there if it does not halt. If it halts, packing strictly
exceeds its integer and rank is strictly below its integer.
Providing the relevant integer as part of each output proves the
reductions.
\end{proof}

The last proposition allows a threshold depending effectively
on the input. We do not infer from it completeness for one
universal integer threshold. Conversely the proof of
Theorem~\ref{thm:index} concerns algorithms for all precisions
of one value. No single strict comparison plays that role.

\section{Eventual lower bounds for the dimension}\label{sec:rate}

A noncomputable value has no computable modulus of convergence
for a computable one-sided approximation. There is a sharper
question. Can a computable schedule reach the requested precision
infinitely often, with no requirement that it recognize its
successful stages? This section transfers the distinction studied
in \cite{HHJ} to the dimensions of finite representations of a
single graph. We first prove a criterion for the transfer, including
the effect of the very long intervals between consecutive readings.

\subsection{Finite searches and successful stages}

Fix one coordinate of \eqref{eq:independent} and let $A$ be the
corresponding c.e.\ set. Write its weights in order as
$\gamma_n=\omega_{r(n-1)+j}$ and define
\[
              \sigma=\sum_{n\in A}\gamma_n,\qquad
              \sigma_s=\sum_{n\in A_s}\gamma_n,
\]
where $(A_s)_{s\ge0}$ is a computable increasing enumeration
by finite sets with union $A$. The weights are positive computable
rationals with
\begin{equation}\label{eq:decay}
          \gamma_{n+1}\le\gamma_n/3,\qquad
          \sum_{i>n}\gamma_i\le 3^{-n-1}.
\end{equation}
The first follows from the gap of at least one unit of time and
$c\ge3$. For the second, the index of the $n$th weight is at
least $n$, and all remaining weight lies strictly after its time.
No superlinear growth of that time is needed here.

For the rank coordinate let $V_D$ be the optimum among equal-rank
representations in ambient dimension at most $D$, over $\R$
or $\C$. For the packing coordinate let $V_D$ be the analogous
packing optimum. For $\Q$ include the bound $D$ also on the
absolute numerators and positive denominators of the entries
of every projection in reduced form. Start with
$D_0=\max(1,|V(W)|)$ so a coordinate representation is available.
Put
\[
          q_D=
          \begin{cases}
           u-V_D &\text{in the rank case, with }\xiK(W)=u-\sigma,\\
           V_D-b &\text{in the packing case, with }\pK(W)=b+\sigma .
          \end{cases}
\]
In both cases $(q_D)_{D\ge D_0}$ is a nondecreasing computable
sequence of rational numbers converging to $\sigma$, and
$q_D\le\sigma$ for every $D$. This uses the finite searches of
Section~\ref{sec:dimension}. There is no requirement that the
sequence of witnesses itself be computably chosen over the reals.
The finite set of rank lists suffices.

Let $d(m)$ be the least allowable bound for a witness within
$2^{-m}$ of the relevant optimum. Thus for $D\ge D_0$,
\begin{equation}\label{eq:precision}
                     d(m)\le D
                      \quad\Longleftrightarrow\quad
                     q_D\ge\sigma-2^{-m}.
\end{equation}
Using upper bounds $D\ge D_0$ even when a smaller witness exists
does not change the existence of a computable bound on any
infinite set of precisions.

\begin{proposition}\label{prop:rate}
For each field and each of the two separate coordinates the
following conditions are equivalent.
\begin{enumerate}
\item There exists a total computable function $g$ with
$d(m)\le g(m)$ for infinitely many $m$.
\item There exists a total computable function $h$ such that
\[
                A\cap[1,n]\subseteq A_{h(n)}
                          \quad\text{for infinitely many }n .
\]
\end{enumerate}
Here the interval is an interval of integers. Condition~2 is
independent of the chosen computable finite-stage enumeration
of $A$.
\end{proposition}

\begin{proof}
Assume condition~2. For each $n\ge1$, search for $D\ge D_0$
with
\[
                       q_D>\sigma_{h(n)}-2^{-n-1}.
\]
This always terminates since $\sigma_{h(n)}\le\sigma$.
On a successful $n$ all missing terms have indices greater than
$n$, hence their total is at most $3^{-n-1}$ by
\eqref{eq:decay}. At the resulting $D$,
\[
                       \sigma-q_D<3^{-n-1}+2^{-n-1}<2^{-n}.
\]
The output of this search provides the required $g(n)$.
Values at any excluded initial arguments can be filled in
arbitrarily.

Conversely suppose condition~1 holds. Increase $g$ to take values
at least $D_0$. Given $m$ compute $q_{g(m)}$ and search for
$s(m)$ such that
\begin{equation}\label{eq:stage}
                       \sigma_{s(m)}>q_{g(m)}-2^{-m}.
\end{equation}
This also terminates at unsuccessful precisions, since
$q_{g(m)}\le\sigma$. At a successful precision \eqref{eq:precision}
implies $\sigma-\sigma_{s(m)}<2^{1-m}$. Define
\[
              p_n=\min\{m\ge1:2^{1-m}<\gamma_n\}.
\]
The integers $p_n$ are computable, strictly increasing and
unbounded by \eqref{eq:decay}. If $m\ge p_n$ is successful,
the enumeration at $s(m)$ must contain every member of $A$
at most $n$. Otherwise the missing weight would be at least
$\gamma_n$.

A subtlety is that the successful $m$ need not belong to the
range of $n\mapsto p_n$. Use the finite maximum
\[
                h(n)=\max\{s(m):p_n\le m<p_{n+1}\}.
\]
This is a total computable function, with no time bound needed.
Every interval containing a successful precision gives a successful
$n$. Infinitely many intervals do so because each is finite.
This proves condition~2.

Finally given two enumerations of the same set, the finite
subset listed by the first through any prescribed stage is
eventually contained in a stage of the second. Searching for
such a stage is effective and terminates by equality of the two
unions. Composition transfers condition~2 to the second
enumeration.
\end{proof}

The equivalence uses only existence of a computable schedule.
No test for success at its current argument is performed. In
\eqref{eq:stage} it is important to search using a lower estimate
from a bounded optimization. Using an arbitrary two-sided
approximation without an upper or lower guarantee could prevent
termination at the other arguments.

\subsection{A complete c.e.\ set with no such schedule}

For clarity we give a direct construction, using the delayed
enumeration idea in the separation result of
\cite[Theorem~17]{HHJ}. We force completeness at the same time.
Let $\varphi_e$ list all partial computable functions from
positive integers to nonnegative integers. Define
\[
              a_{e,j}=2^{e+1}(2j+1),\qquad e,j\ge0 .
\]
These positions are distinct and even, and for fixed $e$ they
form an increasing unbounded sequence.

\begin{lemma}\label{lem:slowset}
There is a complete c.e.\ set $A$ for which every total computable
$h$ satisfies
\[
               A\cap[1,n]\not\subseteq A_{h(n)}
                    \qquad\text{for all sufficiently large }n.
\]
\end{lemma}
\begin{proof}
At the odd positions put $2i+1$ into $A$ if $i\in K_0$.
For each even position $a_{e,j}$ wait until all the finitely
many computations
\[
                  \varphi_e(n),\qquad a_{e,j}\le n<a_{e,j+1},
\]
have halted. If this happens enumerate $a_{e,j}$ only at a stage
strictly larger than every output in this list. One explicit
implementation at stage $s$ considers the pairs $e,j\le s$,
simulates the listed computations for $s$ steps each and checks
that all outputs are less than $s$. This is a finite calculation
even when an interval is very large. Along with the odd positions
seen by stage $s$, add all the eligible even positions. This
specifies an increasing computable enumeration by finite sets.

The odd positions give $K_0\le_T A$, and $A$ is c.e.
Now let $h=\varphi_e$ be total. For every $n\ge a_{e,0}$ there
is $j$ with $a_{e,j}\le n<a_{e,j+1}$. The position $a_{e,j}$
eventually enters $A$, and it cannot enter by stage $h(n)$.
That member of $A\cap[1,n]$ is therefore missing. Distinct
columns of even positions do not interfere, and the odd coding
does not affect the required delay.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fast}]
Use the same set of Lemma~\ref{lem:slowset} for both inputs in
\eqref{eq:independent}. The resulting graph has the prescribed
diameters and its rank and packing values have degree $\hop$.
By Proposition~\ref{prop:rate} no computable function bounds
$d(m)$ at infinitely many precisions, for either parameter with
the indicated convention for each field. Thus for every such
function $g$ we have $d(m)>g(m)$ eventually.
\end{proof}

The graph can also be required to have algebraically independent
rank and packing values. The two copies of the delayed set already
occupy disjoint index classes in the schedule and are infinite.
It suffices to choose the delays of Section~\ref{sec:gaps} and
use Proposition~\ref{prop:independence}. At any prescribed finite
list of graphs one can repeat the construction with distinct
index classes in one common program.

\subsection{An infinitely-often upper bound in the same degree}

To see that degree alone does not determine this behavior we
give the complementary construction. This is the moving sequence
argument of \cite[Section~5]{HHJ} specialized to a complete c.e.\
set. We give the details to make clear why coding complete
information need not force the preceding delay property.

Choose a total computable injection $f$ whose range is an
infinite complete c.e.\ set $K_0$ of nonnegative integers.
One obtains it by waiting for successive distinct outputs of
an enumeration of $K_0$. Maintain increasing positions
$z_i(0)=i+1$ for $i\ge0$. At stage $t$ enumerate
\[
                         b_t=z_{f(t)}(t)
\]
into a set $B$, and then put
\begin{equation}\label{eq:positions}
 z_i(t+1)=
 \begin{cases}
 z_i(t)&i\le f(t),\\
 z_i(t)+1+\max\{t,b_0,\ldots,b_t\}&i>f(t).
 \end{cases}
\end{equation}
Only finitely many positions need to be evaluated at each
stage. For a particular index one can compute its current value
from the finite history. Write $B_s=\{b_t:t<s\}$.

\begin{lemma}\label{lem:easyset}
The set $B$ is complete c.e.\ and for infinitely many positive
$n$ one has $B\cap[1,n]\subseteq B_{n+1}$.
\end{lemma}
\begin{proof}
The positions stay strictly increasing in $i$, as each update
moves an entire final interval by the same positive integer.
Each fixed $i$ eventually stops moving, since the injection $f$
can take a value below $i$ only finitely many times. Let $z_i$
be its final value. If $t\ge z_i$ and $f(t)<i$, the update
would give $z_i(t+1)>t\ge z_i$, an impossibility. No update
from time $z_i$ onward can move position $i$. For $t\ge z_i$
we have
\[
                       b_t=z_{f(t)}(t)\ge z_i(t)=z_i .
\]
Thus with $n=z_i-1$ all members at most $n$ have already
appeared in $B_{n+1}$. The final positions are strictly increasing,
so these $n$ give infinitely many successful lengths.

To compute $K_0$ from $B$ decide its bits in order. Once all
members of $K_0$ below $i$ are known, wait for those members
to appear among the values of $f$. The resulting history
determines $z_i$, since no further smaller index can occur.
If $i$ itself already appeared, its membership is settled.
Otherwise $z_i$ exceeds every previously emitted $b_t$ if
there was a last move of position $i$ and the history stops
immediately after that move. When there was no move, take the
empty history. More explicitly one may recompute this minimal
history from the list of indices below $i$ by finding their last
occurrence, using length zero for an empty list. Formula
\eqref{eq:positions} makes the new position strictly larger than
the entire preceding output list. From then on no smaller index
appears, and every larger index has a larger position.
Consequently $z_i\in B$ if and only if $f$ subsequently takes
the value $i$. The membership query to $B$ settles the remaining
case. This inductive procedure computes $K_0$, as required.
\end{proof}

For two complete sets the separate tests can be combined.
Use the set of Lemma~\ref{lem:slowset} for rank and that of
Lemma~\ref{lem:easyset} for packing. The resulting graph has two
values of degree $\hop$. Every computable bound on near-optimal
rank dimension fails eventually. Some computable bound on the
corresponding packing dimension succeeds infinitely often. The
roles can be interchanged. This conclusion depends on the choice
of objective even when the graph, the field and the Turing degree
are fixed.

\subsection{Changing the size convention}

Over the real or complex field one may instead bound the common
rank of an equal-rank representation. Let $d_{\rm rank}(m)$ be
the least such rank at precision $2^{-m}$, and let
$d_{\rm amb}(m)$ be the least ambient dimension at that precision.
For any graph of order $n$,
\[
         d_{\rm rank}(m)\le d_{\rm amb}(m)
                          \le (n+1)d_{\rm rank}(m).
\]
The first inequality is immediate. For the second, a witness
of minimum common rank $r$ has dimension at most
$(\xiK(G)+2^{-m})r\le(n+1)r$. The same inequalities apply
over $\Q$ if only dimensions are considered, although the
effective search there was for dimension and height together.
Thus for $\R$ and $\C$ the dichotomy proved above holds also
when dimension is replaced by common rank.

Over $\Q$, using bit lengths instead of absolute values for
the numerator and denominator gives a computably equivalent
size bound. The dimension and entry height bound controls
the length of a dense table of all projection entries by a
computable function. Conversely a length bound in this encoding
bounds both the dimension and heights. In particular for the
delayed example no total computable function of the requested
precision even bounds the length of such a near-optimal rational
table at infinitely many precisions. This statement concerns
an explicit finite-witness encoding and makes no claim about
representations by arbitrary real numbers treated as atomic inputs.

\section{Comparing graph values on a shared clock}\label{sec:comparison}

The interleaved schedule of Theorem~\ref{thm:series} was chosen
to prevent accidental relations between different outputs. For
equality questions it is useful to do the opposite. We now
make all outputs share the same sequence of weights, including
the same individual reading times. This permits comparisons on
graphs with integer offsets known in advance of evaluating their
optima.

\subsection{Parallel readings with one time index}

\begin{proposition}\label{prop:sync}
For a finite tuple of c.e.\ sets $A_1,\ldots,A_r$ and $k\ge0$
there is an effective construction of common weights
$\gamma_n=(1-1/c)c^{-t_n}$ satisfying \eqref{eq:lacunary} and
graphs $W_{ij}$, $1\le i,j\le r$, with $\mathcal D_k$ and
\begin{equation}\label{eq:sync}
 \xiK(W_{ij})=u-\beta_i,\qquad
 \pK(W_{ij})=b+\beta_j,\qquad
 \beta_j=\sum_{n\in A_j}\gamma_n.
\end{equation}
The integers $u,b$ are effective and common to all graphs.
All equalities hold over each of the three fields.
\end{proposition}
\begin{proof}
At step group $n$ generate all $r$ game graphs for the questions
of membership of $n$ in $A_j$. Give all words in all groups
separate addresses. Perform every test for all these games,
keeping the instance index in the program control, and load
the $r$ active words in $r$ dedicated reward registers.
Leave a delay of at least the maximum of their constants
$C_H$ after the last test before making a single reward transition.
The new registers can be filled by separate instructions, so this
uses finitely many more states. Apply the duration loop of
Section~\ref{sec:gaps} to the entire step group. Thus the time
$t_n$ of that reward transition is independent of the coordinate
selected for output.

For output $j$ the reward polynomial at this transition is
$I-J_{n,j}$, using the $j$th dedicated register. All test reports
are retained. The possible shortfall from this reward is paid
by a test of the $j$th game alone, since every such test occurred
before the delay. Other test ranks are nonnegative. The same
four address signs work for all graphs touched by a finite
horizon. For each prescribed sign use the corresponding
zero-error assignment of Lemma~\ref{lem:binaryloss}, amplify
them jointly and use Lemma~\ref{lem:store}. The finite horizon
models therefore attain all target reward fractions with their
own readouts. The calibration event now marks all reward times
for each output.

The size bound $b$ in Section~\ref{sec:effect} can be chosen
as the maximum over the finite list of outputs. Choose $c$
accordingly and apply the finite conversion separately to each
one. This yields the two graphs for each $\beta_j$ as in
\eqref{eq:targetseries}. For every ordered pair of indices
combine the rank graph of the first with the packing graph of
the second by Lemma~\ref{lem:C5}. Equalize the integer offsets
as in the last subsection of Section~\ref{sec:pair}.
\end{proof}

The sequence of weights can depend on the whole input tuple.
In particular the conclusion does not assert that constructing
graphs independently with two different clocks gives a test for
equality of the associated sets. The comparisons below always use
one application of Proposition~\ref{prop:sync} to the full tuple.

\begin{lemma}\label{lem:order}
For the values in \eqref{eq:sync} one has $\beta_i=\beta_j$
if and only if $A_i=A_j$. If the sets differ, the larger value
corresponds to the set containing the least member of their
symmetric difference.
\end{lemma}
\begin{proof}
The common terms cancel. At the first different index the weight
exceeds the sum of all later weights by \eqref{eq:separation}.
This determines the sign, independently of how many later
indices differ or how long they take to enter the sets.
\end{proof}

\subsection{Equality of two graph values}

We call a predicate $\Pi^0_2$ if it can be written with a universal
block followed by an existential block over a computable relation.
There is a useful upper bound even for expressions involving both
parameters and arbitrary signs of coefficients.

\begin{lemma}\label{lem:limitcomparison}
Let $p$ be a polynomial with rational coefficients in finitely
many variables, each of which is the rank or packing value of a
specified finite graph over one of the three fields. Uniformly in
all these finite inputs, equality $p=0$ is $\Pi^0_2$, and the
strict comparison $p>0$ is $\Sigma^0_2$.
\end{lemma}
\begin{proof}
Evaluate $p$ on the computable rational approximants at stage $s$
for all variables, obtaining a rational $p_s$. The sequence
converges to the required value, whether or not it is monotone.
It converges to zero if and only if
\[
           \forall m\ \forall N\ \exists s\ge N\quad |p_s|<2^{-m}.
\]
Indeed, a nonzero limit has positive distance from zero at all
sufficiently late stages. The limit is strictly positive if and
only if
\[
           \exists m\ \exists N\ \forall s\ge N\quad p_s>2^{-m}.
\]
A positive limit admits such a strict lower threshold, and
the condition implies a positive weak lower bound on the limit.
All comparisons in the matrices of these formulas are rational.
\end{proof}

\begin{theorem}\label{thm:compare}
For either parameter and any of the three fields, equality of the
values on two given graphs is $\Pi^0_2$-complete. Strict comparison
in either prescribed direction is $\Sigma^0_2$-complete. It is also
$\Pi^0_2$-complete to decide whether
\[
                       \xiK(G)+\pK(G)=m
\]
for an input graph and input integer $m$. The hardness assertions
hold on $\mathcal D_k$ for every fixed $k$.
\end{theorem}
\begin{proof}
The upper bounds follow from Lemma~\ref{lem:limitcomparison}.
For a general predicate $\forall n\ge1\ \exists t\ R(e,n,t)$
with decidable $R$, enumerate
\[
              A_e=\{n\ge1:\exists t\ R(e,n,t)\},\qquad
              F=\{1,2,3,\ldots\}.
\]
Use the common clock construction on $A_e,F$. In the positive
case the two series agree. In the negative case
$\beta_{A_e}<\beta_F$ because the missing set of indices is
nonempty and all weights are positive. Compare the two diagonal
graphs $W_{11}$ and $W_{22}$. Their ranks agree exactly in the
positive case, and so do their packing numbers. In the negative
case their packing numbers are strictly ordered, and their ranks
are strictly ordered in the opposite direction. Interchanging
the two graphs gives the other direction. This proves both
completeness assertions by taking complements for the strict
comparison reductions. For the last question use $W_{12}$ and
$m=u+b$. Its sum is $m+\beta_F-\beta_{A_e}$, as required.
\end{proof}

The same proof shows that deciding whether the sum is an integer,
with no integer supplied, is $\Pi^0_2$-complete. For hardness the
added difference lies in $[0,1/c]$. For membership use the finitely
many possible integers from $2$ through $2|V(G)|$ and test whether
the product of the corresponding linear factors vanishes by
Lemma~\ref{lem:limitcomparison}. Equivalently one can take the
distance of each rational approximant to the nearest integer.
Convergence makes this distance tend to zero precisely in the
integer case.

\subsection{What equality detects at a fixed precision}

The reduction from equality of sets admits a quantitative version.
If the clock is common and the first unequal bit is at $n$, then
\begin{equation}\label{eq:firstdiff}
        (c-2)c^{-(t_n+1)}
        \le |\beta_i-\beta_j|
        \le c^{-t_n}.
\end{equation}
The left side follows from the separation lemma, the right
side by bounding the sum of the weight at $n$ and all later
times. The intervals in \eqref{eq:firstdiff} for successive
$n$ have disjoint interiors when $c\ge3$ and $t_{n+1}\ge t_n+1$.
For $c=3$ equality of endpoints is possible with the crude tail
bound. Our delay construction leaves at least one intervening
step, so in the constructed examples the intervals are separated.

A computable positive lower bound for the difference of distinct
values as a function of the input size alone would have consequences
even without an algorithm for producing individual approximations.
For the specific paired construction, a bound given effectively
on the pair itself would bound the first possible discrepancy,
using the upper estimate in \eqref{eq:firstdiff}. To obtain a
contradiction we must still account for decidability of the
individual bits. For this purpose use only decidable sets with
uniform decision procedures.

\begin{corollary}\label{cor:noseparation}
There is no total computable function assigning to every pair of
finite graphs a positive rational lower bound on the absolute difference
of their distinct projective ranks. The same assertion holds
for packing numbers. Even on a computable sequence of pairs
with uniformly computable values, such a positive bound need
not exist.
\end{corollary}
\begin{proof}
For machine $e$ let $A_e$ contain the unique positive integer
$n$ such that the machine first halts after $n-1$ steps, and be
empty if it never halts. Membership of $n$ is decidable uniformly
by a bounded simulation. Use $A_e$ and the empty set as inputs to
Proposition~\ref{prop:sync}, comparing the two diagonal graphs.
Their values are uniformly computable by truncation using
\eqref{eq:decay}. In fact these values are rational, since a
single term is used at most. Their difference vanishes exactly
when the machine never halts. If a total computable positive
separation bound were available, estimate each value to less
than one quarter of that bound and compare the absolute
difference of the two estimates with half the bound. This
would decide halting. The argument works with either objective
and for each $k$.
\end{proof}

The last argument assumes a lower bound required to terminate also
on equal inputs. A search which terminates only on unequal pairs
can supply a positive separation in a uniformly computable family
by waiting for disjoint approximation intervals. There is no
conflict between these two facts.

\section{When two readings share infinitely many terms}\label{sec:relations}

The simultaneous construction gives more than an order test.
We can determine the full ideal of rational polynomial relations
among the readings from the pattern in which the sets overlap.
This also separates exact equality from equality up to a rational
translation.

\subsection{The affine space of repeated membership patterns}

For the $r$ series of \eqref{eq:sync} let
\[
       v_n=(\indicator_{n\in A_1},\ldots,\indicator_{n\in A_r})
                   \in\{0,1\}^r,\qquad
       \beta=\sum_{n\ge1}\gamma_n v_n.
\]
Write $\mathcal V$ for the set of the binary vectors which occur
infinitely often as $v_n$, and define
\[
       V=\operatorname{span}_{\Q}\mathcal V,\qquad
       a=\sum_{\{n:v_n\notin\mathcal V\}}\gamma_n v_n .
\]
There are finitely many possible vectors. Each vector outside
$\mathcal V$ occurs only finitely often, so $a$ is a rational
vector. We are describing the resulting numbers. We make no
effectivity assertion about finding $\mathcal V$ or computing $a$
from indices of the c.e.\ sets.

\begin{theorem}\label{thm:ideal}
The rational polynomials vanishing at $\beta$ are exactly those
vanishing identically on the affine space
$a+\operatorname{span}_{\R}\mathcal V$.
In particular the ideal of rational relations is generated
by the linear polynomials
\[
                         w^{\mathsf T}(X-a),
                      \qquad w\in V^\perp\subseteq\Q^r,
\]
and
\[
                  \operatorname{trdeg}_{\Q}
                        \Q(\beta_1,\ldots,\beta_r)=\dim_{\Q} V.
\]
The corresponding statements for graph values related to
$\beta$ by integer shifts and coordinate sign changes follow
by applying those transformations to the affine space.
\end{theorem}
\begin{proof}
For each nonzero vector $v\in\mathcal V$ put
\[
                         y_v=\sum_{n:v_n=v}\gamma_n.
\]
The support sets of these series are disjoint and infinite.
Since the times satisfy \eqref{eq:lacunary}, the numbers $y_v$
are algebraically independent by Proposition~\ref{prop:independence}.
The zero vector, even if it occurs infinitely often, contributes
nothing. The exact vector identity is
\begin{equation}\label{eq:linear}
                      \beta=a+\sum_{v\in\mathcal V,\,v\ne0}
                                             y_v v.
\end{equation}
For a rational polynomial $P$, substitute $a+\sum_v Y_v v$
for its argument. If $P(\beta)=0$, algebraic independence forces
the resulting polynomial in the indeterminates $Y_v$ to be
identically zero. Its real arguments range over the whole
specified affine space. Conversely $\beta$ lies in that affine
space by \eqref{eq:linear}, proving the vanishing criterion.
If there are no nonzero infinitely recurring vectors this simply
asserts that $\beta=a$.

Translate by $a$ and make an invertible rational linear change
of coordinates carrying $V$ to the span of the first $d=\dim V$
coordinate vectors. Such a change exists by extending a basis.
A polynomial vanishes on that coordinate space precisely when
every monomial with nonzero coefficient uses at least one of
the last $r-d$ variables. This proves the generation assertion
after undoing the transformation. The first $d$ transformed
coordinates of $\beta$ satisfy no nonzero polynomial relation,
since such a relation could not vanish identically on the
coordinate space. The other coordinates vanish. This also proves
the transcendence degree formula.
\end{proof}

Unlike an assertion of mere linear independence, the theorem
rules out every additional nonlinear identity. For example,
if the infinitely recurring columns span all of $\Q^r$, no
nontrivial polynomial in the graph values can vanish, even
when the corresponding sets all have the same degree.

\subsection{A rational-difference criterion}

\begin{corollary}\label{cor:symdiff}
With the notation of Proposition~\ref{prop:sync},
\[
          \beta_i-\beta_j\in\Q
               \quad\Longleftrightarrow\quad
          \beta_i-\beta_j\ \text{is algebraic}
               \quad\Longleftrightarrow\quad
                     |A_i\mathbin{\triangle}A_j|<\infty .
\]
If the symmetric difference is infinite the difference of the
two series is Liouville.
\end{corollary}
\begin{proof}
A finite symmetric difference leaves a finite rational sum.
For an infinite symmetric difference some infinitely recurring
vector has unequal $i$th and $j$th entries. The linear functional
$X_i-X_j$ is then nonconstant on the affine space of
Theorem~\ref{thm:ideal}. If a nonzero univariate polynomial
annihilated the difference, its composition with this functional
would vanish on that whole space and hence at every real value
of the functional, which is impossible.

For the Liouville assertion truncate after $s$ readings. The
difference of partial sums has denominator dividing $c^{t_s+1}$
and the error is at most $c^{-t_{s+1}}$ by bounding the absolute
values of the signed terms. The error is nonzero because the
difference is transcendental. Apply the estimate of
Lemma~\ref{lem:liouville}.
\end{proof}

In terms of one graph $W_{ij}$ the quantity
$\xiK(W_{ij})+\pK(W_{ij})-(u+b)$ is $\beta_j-\beta_i$.
It detects equality by vanishing and detects equality modulo
finite symmetric difference by rationality. The latter criterion
can hold for sets giving distinct noncomputable values. For
instance if $A$ is a complete c.e.\ subset of the positive even
integers and $A'=A\cup\{1\}$, the rank and packing in $W_{12}$
are both noncomputable. Their sum exceeds the integer offset
by exactly $\gamma_1$. If $A'$ instead contains all positive odd
integers as well as $A$, both degrees stay the same and the
excess is a computable Liouville number.

\subsection{Prescribing a finite pattern}

Three independent sets of times give a small example. Partition
positive integers into three infinite computable classes and
assign the membership vectors
\[
             (1,1,0),\qquad (1,0,1),\qquad (0,1,1)
\]
to the three classes. The matrix of these columns has determinant
$-2$, so the three series are algebraically independent despite
each support meeting both of the others in infinitely many
indices. If only the first two vectors recur, with no third
column at all, then $\beta_1=\beta_2+\beta_3$. The ideal of
relations is generated by this equation. A finite number of
occurrences of the third vector changes its right hand side
by a rational constant determined by those occurrences.
Explicitly each weight $\gamma_n$ of the third vector contributes
$-2\gamma_n$ to $\beta_1-\beta_2-\beta_3$.

More generally let $M$ be any finite matrix with $r$ rows,
entries in $\{0,1\}$ and at least one column. Choose an infinite
computable class of times for each column by cycling through them.
At a time of that class assign the corresponding column vector.
The membership sets are computable and hence c.e. The resulting
vector $\beta$ has relation ideal precisely the ideal of the
column space over $\Q$, which is cut out by its rational linear
equations. Taking the graphs $W_{ii}$ and observing their packing
numbers minus $b$ realizes this assertion by a finite list of
graphs. This is a construction for rational spans of binary
columns. It does not require that an arbitrary rational vector
space have a binary spanning set.

One may prescribe a separate c.e.\ set $S_l$ for each column
$l$ by retaining that column on its allotted class only at
positions whose local index is in $S_l$, using the zero vector
otherwise. Because the classes are disjoint and decidable, the
set determining row $j$ is c.e.\ uniformly in the column programs.
From its membership oracle one can read all $S_l$ for which
$M_{jl}=1$ by restricting to the corresponding classes, and
these sets in turn determine the row. Therefore the degree
of the $j$th coordinate is precisely the least upper bound
of the degrees of those $S_l$, with the empty join interpreted
as the computable degree. To see the least-upper-bound assertion
directly, any oracle which computes each of the indicated finitely
many sets can decide the row by first computing the class of
the queried index. The restrictions prove the reverse inequality.
If each $S_l$ is infinite, the span of recurring columns is still
the column space of $M$. Making all $S_l$ infinite by the
even-position insertion in the proof of
Theorem~\ref{thm:arithmetic} preserves their degrees. This gives
examples where the algebraic relations and the propagation of
computational information are controlled by the same incidence
matrix.

\section{Stability under errors measured by rank}\label{sec:stability}

One may wonder whether the computability results depend on enforcing
every projection identity exactly. In rank distance there is a
direct answer for the final optimization problems. We give a
quantitative estimate which is independent of the earlier encoding.
It also describes the effect of charging for rank defects in an
unconstrained matrix optimization.

\subsection{Trimming an arbitrary matrix family}

Let $G$ have $n$ vertices, maximum degree $\Delta_G$ and $e$ edges.
On a $D$-dimensional standard space take arbitrary matrices $A_v$,
one per vertex, over $\KK$. Write
\[
 \eta=\max\left(
       \max_v d(A_v-A_v^*),\
       \max_v d(A_v^2-A_v),\
       \max_{uv\in E(G)} d(A_uA_v)\right),
\]
where the last maximum uses both orientations and the maximum of
an empty family of errors is zero. Set
\[
      R(A)=\frac1D\min_v d(A_v),\qquad
      S(A)=\frac1D\sum_v d(A_v).
\]
No equal-rank hypothesis or global norm bound is imposed on
the matrices. The use of a minimum in $R$ allows for different
losses at different vertices.

\begin{proposition}\label{prop:stability}
There are orthogonal projections $P_v$ in the same dimension,
orthogonal on all edges, such that
\[
              d(P_v-A_v)\le (5+11\deg_G(v))\eta.
\]
Consequently
\begin{align}
 R(A)&\le \frac1{\xiK(G)}+(5+11\Delta_G)\frac\eta D,
                                      \label{eq:Rstability}\\
 S(A)&\le \pK(G)+(5n+22e)\frac\eta D .
                                      \label{eq:Sstability}
\end{align}
\end{proposition}
\begin{proof}
Set $H_v=(A_v+A_v^*)/2$. It differs from $A_v$ by rank at most
$\eta$. The defect $H_v^2-H_v$ has rank at most $4\eta$, by
the original idempotence bound, two product replacements and
one linear replacement. On its kernel keep $H_v$, and set it
to zero on the orthogonal complement. This produces an orthogonal
projection $Q_v$ at rank distance at most $5\eta$ from $A_v$.
The kernel and its complement are invariant under $H_v$.
Over $\Q$ the resulting projection remains rational.

Along an oriented edge we have $d(Q_uQ_v)\le11\eta$. In the
image of $Q_v$ impose the kernel of each $Q_u$ with $u\sim v$,
losing at most $11\deg_G(v)\eta$ dimensions. Take $P_v$ to be
the orthogonal projection onto the resulting space. Because its
image lies in $\im Q_v$, the difference $Q_v-P_v$ is the
projection onto the space removed, with rank equal to the
loss. This gives the asserted rank distances and the edge
conditions simultaneously.

For the packing estimate sum the individual losses, noting that
the sum of the degrees is $2e$. For the equal-rank estimate, trim
all retained spaces further to their minimum dimension $r$.
If it is zero, the inequality follows directly from the loss
bound at a vertex where it is zero. Otherwise $r/D\le1/\xiK(G)$.
The decrease of the minimum rank from the original family to
the retained one is at most the largest individual loss.
\end{proof}

\subsection{Exact penalties and vanishing errors}

Taking suprema over all matrix families and dimensions in
\eqref{eq:Rstability}--\eqref{eq:Sstability} gives identities
\begin{align*}
 \frac1{\xiK(G)}
   &=\sup_{D,A}\left(R(A)-(5+11\Delta_G)\frac{\eta}{D}\right),\\
 \pK(G)
   &=\sup_{D,A}\left(S(A)-(5n+22e)\frac{\eta}{D}\right).
\end{align*}
Indeed exact witnesses have $\eta=0$, and trimming to a common
rank realizes the reciprocal formulation of projective rank.
Thus even an optimization without feasibility constraints on
the individual matrices can have either prescribed c.e.\ degree,
using only the ranks of the displayed polynomials, a minimum or
a sum, and an integral penalty. The degrees for the reciprocal
are unchanged since $1\le\xiK(G)\le n$.

For a sequence with $D\to\infty$ and $\eta=o(D)$, taking upper
limits in the inequalities drops the penalty terms. Conversely
one can amplify any sequence of exact near-optimal witnesses
to ensure that dimensions tend to infinity. It follows that
the suprema of $\limsup R(A)$ and $\limsup S(A)$ over all these
approximate sequences are the exact values $1/\xiK(G)$ and
$\pK(G)$. The sequence need not admit any effective description.
These statements use relative rank error throughout.

To see the significance of that last qualification, take the
first coordinate projection $P$ in $\R^2$ and let $Q_\epsilon$
project onto the line spanned by $(\epsilon,1)$ for $\epsilon>0$.
Both are exact projections and
\[
                  d(PQ_\epsilon)=1,\qquad
                  \|PQ_\epsilon\|_{\mathrm{HS}}^2
                              =\frac{\epsilon^2}{1+\epsilon^2}.
\]
Repeating the two-dimensional example in arbitrarily many
blocks keeps the normalized product rank equal to $1/2$ while
the normalized squared Hilbert--Schmidt norm can be arbitrarily
small. The subspace trimming estimate therefore cannot simply be
applied to small tracial overlaps. We draw no equality conclusion
for a different notion of approximation from this example.

\section{Finite instances and reproducible checks}\label{sec:examples}

The proofs of the graph identities range over arbitrary dimensions.
The following calculations test selected finite parts of the
construction. We give the matrices, the ranges of the finite tests and the identities that determine their outcomes.

\subsection{Two small layer graphs}

For an edgeless graph $H=I_n$, putting the full space at every
vertex gives $\pK(H)=n$. In the layer construction there are no
within-layer conflicts. Give every vertex in a layer the line of
its own anchor in an $n$-dimensional coordinate system. For a
cross-layer edge the two lines are distinct and orthogonal.
The anchor clique forces dimension at least $nr$ at common rank
$r$, verifying $\xiK(A(I_n))=n$ directly.

For $H=K_n$, the packing optimum is one. With one nonzero
one-dimensional packing space and all other spaces zero, the
construction uses $n$ anchor lines and $n-1$ private lines.
In each layer the distinguished index uses its anchor, and
every other index uses its own private line shared across
layers. This gives $2n-1$ colors and the same upper bound for
projective rank. For the reverse bound, all $n$ members of one
layer and the other $n-1$ anchors form a clique. In both examples
the layer identity holds with an integer optimum achieved at
common rank one. General packings need not have that form.

\subsection{A five-cycle example before taking limits}

In Lemma~\ref{lem:C5} take $X=K_3$, $B=K_2$, $s=2$, $a=5$ and
$M=2$. The five groups have orders $3,9,2,2,2$. Their expansion
has eighteen vertices and property $\mathcal D_1$. The formulas
give
\[
                      \xiK(W)=5,\qquad \pK(W)=9 .
\]
A clique of size five is obtained from $X$ and one edge of $Y$.
There is a proper five-coloring by assigning three colors to
$X$ and two new colors to $Y$, then using one of the first three
on $A_0$ and the two new colors on $A_1,A_2$, respectively.
This verifies the rank value independently of the general
construction. A packing of value nine uses one vertex of each
edge component of $Y$, the five isolated vertices of $Y$, and
the two vertices of $A_2$, all with full space. To check the
upper bound alone let $y$ be the fraction of the dimension
spanned by $Y$. The contributions from $Y$, $X\cup A_0$ and
$A_1\cup A_2$ are at most $7y$, $3(1-y)$ and $2$ respectively.
Here the second estimate uses the actual packing number one
of $X$ instead of its order. The total is at most nine.

\subsection{Finite checks of the sign and address conventions}

For the two doublings, take the symmetric signed permutation
matrices of order three. The identity permutation has eight
choices of signs. Each of the three transpositions has four,
since its two interchanged positions must have the same sign.
This gives $20$ matrices and $400$ ordered pairs $(i,j)$. For
each pair set $k=iji$. The first extension is checked on all
$400$ pairs. Exactly $304$ satisfy $jk=kj$. For these pairs the
second extension gives six triples $(a,b,c)$ apiece. The tests
are symmetry of the three matrices, $ab=ba=c$ and $c^2=I_6$.
All $1824$ triples satisfy these identities.

To see how an error of orientation could be detected, prescribe
the four site actions
\[
 R,\quad Z,\quad -R,\quad -Z,\qquad
 R=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
The first two anticommute. A basis label at each site is a pair
$(d,u)$, where $d$ chooses the summand and $u$ chooses the basis
vector in that summand. For a prescribed action $A$ use
$\operatorname{diag}(A,I_2)$ there. The four sites have $4^4=256$
joint labels. For address $j$ interchange the summands at site zero,
shift the sites cyclically to the right by $j$, apply the diagonal
actions and shift back. Repeat this operation once. The summand
at site zero has now changed twice, so precisely one of the two
visits there applies the addressed sign. The other sites each
apply the same sign twice or the identity twice. Thus all
$4\cdot256$ cases give the prescribed image, including its scalar
sign. Reversing the shift interchanges the roles of $Z$ and $-Z$
at the two odd addresses, an error invisible to a rank test.

For the level calculation take $3\le c\le9$ and $2\le m\le7$.
Put $n_t=c^{m-1-t}$ for $0\le t<m$ and $n=\sum_t n_t$. In each
of these $42$ cases the weight check reduces to the integer
identities
\[
 c\sum_{t=1}^{m-1}n_t=n-1,\qquad
 (c^m-1)n_t=n(c-1)c^{m-1-t}.
\]
Both follow by summing the geometric progression. The first
records the missing last copy, and the second records the exact
normalization before passage to the limit.

Finally there are $2(1+18)=38$ diameter tests for the preceding
graph and its complement, allowing no deletion or deletion of
one vertex. In either graph the five groups occur in cyclic
order, and each retains at least one vertex. Two nonadjacent
vertices in the same group have a common neighbor in an adjacent
group. For nonadjacent vertices in distinct groups the middle
group on a two-edge path supplies the common neighbor. Some pair
of groups remains nonadjacent, so the diameter is exactly two.

These calculations test signs, indexing and normalization in
finite cases. The estimates for arbitrary matrices and the passage
to the infinite sequence rely on the arguments of the earlier
sections.

\section*{Generative AI disclosure}
Generative AI was used extensively to develop the arguments, write
the manuscript, locate literature and check the proofs. These checks
do not constitute independent human refereeing or formal verification.

\end{document}